\documentclass[final,3p,times]{elsarticle}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{url}
\usepackage{hyperref}
\hypersetup{colorlinks=true,allcolors=blue}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{amsmath}
\usepackage{mathtools}
\usepackage{caption}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{tabularx}
\usepackage{booktabs}
\usepackage{siunitx}
\usepackage{array}
\usepackage{float}
\usepackage{longtable}
\usepackage{algorithm}
\usepackage{algpseudocode}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\makeatletter
\providecommand{\theHALG@line}{}
\renewcommand{\theHALG@line}{\thealgorithm.\arabic{ALG@line}}
\makeatother

\theoremstyle{plain}
\newtheorem{Theorem}{Theorem}[section]
\newtheorem{Lemma}[Theorem]{Lemma}
\newtheorem{Proposition}[Theorem]{Proposition}
\newtheorem{Corollary}[Theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{Remark}[Theorem]{Remark}

\journal{Hexagon}

\begin{document}

\begin{frontmatter}

\title{Robin's Inequality at Colossally Abundant Numbers and Nicolas' Inequality at Their Largest Prime Factor}

\author{Frank Vega}

\address{Information Physics Institute, 840 W 67th St, Hialeah, FL 33012, USA}

\ead{vega.frank@gmail.com}

\begin{abstract}
Robin's criterion states that the Riemann Hypothesis holds if and only if $\sigma(n) < e^{\gamma} \cdot n \cdot \log\log n$ for every $n > 5040$, and Nicolas' criterion states that it holds if and only if $c(q) = \log(q\#/\varphi(q\#)) - \gamma - \log\log\theta(q) > 0$ for every prime $q$, where $q\#$ is the primorial of $q$ and $\theta$ is the Chebyshev function. Let $N$ be a colossally abundant number, let $\xi(N)$ be the real number associated with $N$ by Nicolas, and let $q$ be the largest prime not exceeding $\xi(N)$. Writing $\Delta(N) = \log(\sigma(N)/N) - \gamma - \log\log\log N$, we prove without any hypothesis that, whenever $\log q \geq 31$, $1.353/(\sqrt{q} \log^{2} q) \leq \Delta(N) - c(q) + 2\sqrt{2}/(\sqrt{q} \log q) \leq 3.970/(\sqrt{q} \log^{2} q)$. The range $\log q \geq 31$ contains the prime $q$ of every colossally abundant counterexample, in accordance with the author's result that the largest prime factor of the least counterexample exceeds $e^{31.018}$. Thus the functions $\Delta(N)$ and $c(q)$ differ by $2\sqrt{2}/(\sqrt{q} \log q)$ up to an explicit error of order $1/(\sqrt{q} \log^{2} q)$. This comparison is two-sided, but it is not an equivalence between Robin's inequality at $N$ and Nicolas' inequality at $q$: it does not decide Robin's inequality at $N$ when $c(q) \sqrt{q} \log q$ lies between $2\sqrt{2}(1 - 1.4035/\log q)$ and $2\sqrt{2}(1 - 0.4787/\log q)$. As consequences, every colossally abundant counterexample to Robin's inequality yields a prime $q$ with $c(q) > 2.70/(\sqrt{q} \log q)$; conversely, every prime $q$ with $\log q \geq 31$ and $c(q) > 2\sqrt{2}(1 - 0.4787/\log q)/(\sqrt{q} \log q)$ yields a colossally abundant counterexample, which gives a derivation of Robin's known theorem on colossally abundant counterexamples from Nicolas' oscillation theorem; and under the Riemann Hypothesis every colossally abundant number with $\log q \geq 31$ satisfies $\Delta(N) < -0.654/(\sqrt{q} \log q)$, in accordance with the constant $2(\sqrt{2}-1)$ of Ramanujan's bound. For superabundant counterexamples, using the exponent bound of Nazardonyavi and Yakubovich, which gives $\log n \geq \psi(p_{k})$ for the largest prime factor $p_{k}$, we prove $c(p_{k}) > 0.9991/(\sqrt{p_{k}} \log p_{k})$, a bound that applies to the least counterexample, which is superabundant, and we show that the least colossally abundant number not smaller than the least counterexample $n$ is itself a counterexample $N$ with $\log N - \log\xi(N) \leq \log n$.
\end{abstract}


\end{frontmatter}


\section{Introduction}

The Riemann Hypothesis (RH) is the conjecture that the Riemann zeta function has its zeros only at the negative even integers and at complex numbers with real part $\frac{1}{2}$~\cite{Bor+08}. It has been called the ``Holy Grail of Mathematics''~\cite{CO15, CO16}, and numerous equivalent formulations exist~\cite{CO03}. One of particular interest here is Robin's criterion~\cite{Rob84}, which asserts that RH is equivalent to the inequality
\begin{equation}\label{eq:robin}
\sigma(n) < e^{\gamma} \cdot n \cdot \log\log n \qquad \text{for every integer } n>5040.
\end{equation}
Here $\gamma \approx 0.57721$ is the Euler--Mascheroni constant, $\sigma(n) = \sum_{d \mid n} d$ is the sum-of-divisors function, and $\log$ denotes the natural logarithm. Gr{\"o}nwall's theorem~\cite{Gro13} states that $\limsup_{n \to \infty} \sigma(n)/(n \log \log n) = e^{\gamma}$, so \eqref{eq:robin} asserts that this limiting value is never attained beyond $5040$. A closely related elementary reformulation in terms of harmonic numbers is due to Lagarias~\cite{Lag02}, and the extremal integers relevant to both criteria have been studied computationally by Briggs~\cite{Bri06} and structurally by Caveney, Nicolas and Sondow~\cite{CNS12}.

It is known that \eqref{eq:robin} holds for many classes of integers: odd integers exceeding $9$ and squarefree integers exceeding $30$~\cite{Cho+07}, sums of two squares exceeding $720$~\cite{Ban+09}, and $t$-free integers for $t = 5, 7, 11$ and $20$~\cite{Cho+07,SP12,BT15,PM21}. Akbary and Friggstad~\cite{AF09} showed that the least counterexample to \eqref{eq:robin}, should one exist, must be a superabundant number, Nazardonyavi and Yakubovich~\cite{NY14} refined this to the smaller class of extremely abundant numbers, and the author proved that its largest prime factor exceeds $e^{31.018}$~\cite{FRA22}. Robin~\cite{Rob84} proved that if RH is false, then \eqref{eq:robin} fails for infinitely many colossally abundant numbers.

A second criterion concerns the primorials $q\# = \prod_{p \leq q} p$. For a real number $x \geq 2$ put
\[
c(x) = \sum_{p \leq x} \log \frac{p}{p-1} - \gamma - \log\log\theta(x),
\]
where $\theta(x) = \sum_{p \leq x} \log p$ is the Chebyshev function, so that $c(q) > 0$ is the inequality $\frac{q\#}{\varphi(q\#)} > e^{\gamma} \cdot \log\log(q\#)$, with $\varphi$ Euler's totient function. Nicolas~\cite{Nic83} proved that $c(x) > 0$ for every $x \geq 2$ if RH is true, and that if RH is false, then $c(x) = \Omega_{\pm}(x^{-b})$ for some $0 < b < \frac{1}{2}$. Under RH, Ramanujan's asymptotic upper bound for $\sigma(n)/n$~\cite{Ram97} contains the term $-\frac{2(\sqrt{2}-1)}{\sqrt{\log n}}$, and Nicolas~\cite{Nic22} gave an effective form of this bound, using the structure of colossally abundant numbers and his estimate~\cite{Nic12} of $c(x)$ under RH.

In this paper we compare Robin's inequality at a colossally abundant number with Nicolas' inequality at its largest prime factor, without assuming RH. For an integer $n \geq 16$ put
\[
\Delta(n) = \log \frac{\sigma(n)}{n} - \gamma - \log\log\log n,
\]
so that Robin's inequality holds for $n > 5040$ if and only if $\Delta(n) < 0$. To each colossally abundant number $N$ Nicolas associates a real number $\xi(N)$~\cite[Definition~4.3]{Nic22}; every prime factor of $N$ is at most $\xi(N)$ (Section~\ref{sec:CA}). Our main result is the following.

\begin{Theorem}\label{thm:main}
Let $N$ be a colossally abundant number, and let $q$ be the largest prime with $q \leq \xi(N)$. If $\log q \geq 31$, then
\[
\frac{1.353}{\sqrt{q} \cdot \log^{2} q} \leq \Delta(N) - c(q) + \frac{2\sqrt{2}}{\sqrt{q} \cdot \log q} \leq \frac{3.970}{\sqrt{q} \cdot \log^{2} q}.
\]
\end{Theorem}

The hypothesis $\log q \geq 31$ of Theorem~\ref{thm:main} covers every colossally abundant counterexample to \eqref{eq:robin}. In~\cite[Theorem~4.2]{FRA22} the author proved that the largest prime factor $p_{k}$ of the least counterexample satisfies $\log p_{k} > 31.018$, and Lemma~\ref{lem:Pboot} gives $\log p_{k} > 31.0319$ for the largest prime factor of every counterexample; since every prime factor of a colossally abundant number $N$ is at most $q$, the prime $q$ of a colossally abundant counterexample satisfies $\log q \geq 31$.

Thus Robin's function at $N$ and Nicolas' function at $q$ differ by $\frac{2\sqrt{2}}{\sqrt{q} \log q}$, up to an explicit error of order $\frac{1}{\sqrt{q} \log^{2} q}$, that is, smaller by a factor $\log q$. The comparison is two-sided, but it is not an equivalence between Robin's inequality at $N$ and Nicolas' inequality at $q$. Theorem~\ref{thm:main} gives $\Delta(N) \geq 0$ when $c(q) \sqrt{q} \log q \geq 2\sqrt{2}\left(1 - \frac{0.4787}{\log q}\right)$ and $\Delta(N) < 0$ when $c(q) \sqrt{q} \log q < 2\sqrt{2}\left(1 - \frac{1.4035}{\log q}\right)$, and it does not determine the sign of $\Delta(N)$ when $c(q) \sqrt{q} \log q$ lies between these two numbers. Remark~\ref{rem:band} lists the terms of the proof that produce this interval.

The relation of Theorem~\ref{thm:main} to earlier work is the following. The comparison of $\sigma(N)/N$ with the Mertens product $\prod_{p \leq \xi(N)} \frac{p}{p-1}$ at colossally abundant numbers goes back to Robin~\cite[Section~4]{Rob84}, and the decomposition used here is that of Nicolas' proof of~\cite[Proposition~5.1]{Nic22}, which gives, under RH and for $\xi(N) \geq 10^{9} + 7$, an upper and a lower bound for $\sigma(N)/N$ in terms of $\log N$. In that proof RH is used in two ways. First, the Mertens product is evaluated by the estimate of $c(x)$ under RH~\cite[(2.16)]{Nic12}, \cite[(1.11)]{Nic22} (Proposition~\ref{prop:NicRH}). Second, the numbers $\log N$, $\theta(\xi(N))$ and $\xi(N)$ are compared in~\cite[Lemma~4.16]{Nic22}, which is stated under RH and whose proof uses the bounds $|\psi(x) - x| \leq \frac{\sqrt{x} \log^{2} x}{8\pi}$ and $|\theta(x) - x| \leq \frac{\sqrt{x} \log^{2} x}{8\pi}$ valid under RH~\cite[(2.7), (2.8)]{Nic22}; the comparison of $\log\log\theta(\xi(N))$ with $\log\log\log N$ in~\cite[Lemma~4.17]{Nic22} is deduced from that lemma. The estimates of the sums over the primes $p \leq \xi(N)$ according to their exponent in~\cite[(5.5)--(5.8)]{Nic22} rest on bounds that do not assume RH. In Theorem~\ref{thm:main} the Mertens product is not evaluated; it is kept inside $c(q)$. The comparison of $\log\log\log N$ with $\log\log\theta(\xi(N))$ is made directly in Lemma~\ref{lem:T1}, by the mean value theorem applied to the difference $\log N - \theta(\xi(N))$, in which $\theta(\xi_{2}(N))$ is estimated by the bounds of B{\"u}the~\cite{But18} and Dusart~\cite{Dus18}, which give $|\theta(t) - t| \leq \frac{0.022}{\log \xi(N)} \cdot t$ for every $t \geq \xi_{2}(N)$ when $\log \xi(N) \geq 31$ (Lemma~\ref{lem:theta}), and $\theta(\xi(N))$ by the bound of Dusart. The sum $\sum_{\xi_{2} < p \leq \xi} \frac{1}{p^{2}}$ is estimated by Stieltjes integration (Lemmas~\ref{lem:tail} and~\ref{lem:S2}), as in~\cite[Lemma~2.1]{Nic22}, and the primes with exponent at least $2$ are treated as in~\cite[(5.5), (5.6)]{Nic22} (Lemma~\ref{lem:IN}). By Proposition~\ref{prop:RH}, a counterexample to \eqref{eq:robin} exists only if RH is false, so an estimate proved under RH does not apply to a counterexample; Theorem~\ref{thm:main} applies to every colossally abundant number with $\log q \geq 31$, whether RH holds or not, and it is used in this way in Corollaries~\ref{cor:CAcounter}, \ref{cor:converse} and~\ref{cor:Robin}. Under RH and for $\xi(N) \geq 10^{9} + 7$, the estimates of~\cite{Nic22} give a narrower interval than Theorem~\ref{thm:main}; Remark~\ref{rem:origin} compares the constants.

Theorem~\ref{thm:main} has the following consequences.
\begin{enumerate}
\item[(1)] Every colossally abundant counterexample to \eqref{eq:robin} yields a prime $q$ with $\log q > 31.03$ and $c(q) > \frac{2.70}{\sqrt{q} \log q}$ (Corollary~\ref{cor:CAcounter}).
\item[(2)] Conversely, every prime $q$ with $\log q \geq 31$ and $c(q) > \frac{2\sqrt{2}}{\sqrt{q} \log q} \left(1 - \frac{0.4787}{\log q}\right)$ yields a colossally abundant counterexample to \eqref{eq:robin} (Corollary~\ref{cor:converse}).
\item[(3)] Nicolas' theorem $c(x) = \Omega_{+}(x^{-b})$ under the failure of RH implies, through (2), Robin's theorem that \eqref{eq:robin} then fails for infinitely many colossally abundant numbers (Corollary~\ref{cor:Robin}).
\item[(4)] Under RH, every colossally abundant number $N$ with $\log q \geq 31$ satisfies $\Delta(N) < -\frac{0.654}{\sqrt{q} \log q}$ (Corollary~\ref{cor:underRH}); the constant $2\sqrt{2} - 2 = 2(\sqrt{2} - 1)$ obtained from Theorem~\ref{thm:main} and the main term of $c(q)$ is the constant of Ramanujan's bound.
\item[(5)] RH holds if and only if $c(q) < \frac{2.70}{\sqrt{q} \log q}$ for every prime $q \geq 10^{9}$ (Corollary~\ref{cor:criterion}). This equivalence also follows from Nicolas' theorem~\cite{Nic83} together with his estimate under RH~\cite{Nic12, Nic22}, and holds with $2.70$ replaced by any constant greater than $2 + \tau = 2.0461\ldots$; Corollary~\ref{cor:criterion} shows that the primes $q$ of item (1) violate it.
\end{enumerate}

For superabundant counterexamples, which need not be colossally abundant, we prove the following (Section~\ref{sec:SA}).
\begin{enumerate}
\item[(6)] Every superabundant number $n$ with largest prime factor $p_{k}$ satisfies $\log n \geq \psi(p_{k})$ (Lemma~\ref{lem:NYexp}, following~\cite{NY14}), and every superabundant counterexample satisfies $c(p_{k}) > \frac{0.9991}{\sqrt{p_{k}} \log p_{k}}$ (Theorem~\ref{thm:nicSA}).
\item[(7)] If $n$ is the least counterexample, then the least colossally abundant number $N \geq n$ is a counterexample, and $\log N - \log\xi(N) \leq \log n \leq \log N$ (Corollary~\ref{cor:leastCA}).
\end{enumerate}

The status of these statements with respect to the literature is as follows. Items (3) and (5) are derivations of known results: item (3) recovers Robin's theorem (Proposition~\ref{prop:infCA}) from Nicolas' theorem (Proposition~\ref{prop:Nic83}) by means of Theorem~\ref{thm:main}, and the equivalence of item (5) also follows from the results of Nicolas, as stated there. The first claim of item (6) is due to Nazardonyavi and Yakubovich~\cite{NY14}, and item (7) is obtained by combining two results of Robin and Nicolas (Proposition~\ref{prop:CAstruct}~(f) and~(g)) with item (1). Theorem~\ref{thm:main}, items (1), (2) and (4), and the second claim of item (6) are proved in this paper.

The proofs use the description of colossally abundant numbers by Alaoglu and Erd\H{o}s~\cite{AE44}, Robin~\cite{Rob84} and Nicolas~\cite{Nic22}, explicit estimates for the Chebyshev function of Rosser and Schoenfeld~\cite{RS62}, B{\"u}the~\cite{But18} and Dusart~\cite{Dus18}, the estimate of Axler~\cite{Axl18} for the Mertens product, and the numerical verification of \eqref{eq:robin} for all $5040 < n \leq 10^{10^{13.11485}}$ due to Morrill and Platt~\cite{PM21}. Section~\ref{sec:background} collects these results, Section~\ref{sec:CA} proves Theorem~\ref{thm:main}, Section~\ref{sec:cons} derives its consequences, Section~\ref{sec:SA} treats superabundant counterexamples, and Section~\ref{sec:computation} describes the computer verification of the numerical constants.


\section{Background}\label{sec:background}

We write $I(n) = \frac{\sigma(n)}{n}$ for the abundancy index, and we say that \emph{Robin's inequality holds for $n$} if $I(n) < e^{\gamma} \cdot \log\log n$. An integer $n > 5040$ for which Robin's inequality does not hold is called a \emph{counterexample}. We write $\psi(x) = \sum_{p^{j} \leq x} \log p = \sum_{j \geq 1} \theta(x^{1/j})$ for the second Chebyshev function, so that $\psi(x) = \sum_{q \leq x} \left\lfloor \frac{\log x}{\log q} \right\rfloor \log q$ and $\psi(x) \geq \theta(x) + \theta(\sqrt{x})$. For a prime $p$ we write $p\# = \prod_{q \leq p} q$, so that $\log(p\#) = \theta(p)$, and $p_{1} = 2 < p_{2} = 3 < \cdots$ denotes the sequence of primes. Since $\sum_{p \leq x} \log \frac{p}{p-1}$ and $\theta(x)$ change only at primes, $c(x) = c(q)$ when $q$ is the largest prime with $q \leq x$.

\subsection{Robin's Criterion and Counterexamples}

\begin{Proposition}\label{prop:RH}
Robin's inequality holds for all natural numbers $n > 5040$ if and only if the Riemann Hypothesis is true~\cite[Theorem~1, p.~188]{Rob84}.
\end{Proposition}

\begin{Proposition}\label{prop:Choie}
For $n > 1$, $I(n) < \prod_{q \mid n} \frac{q}{q-1} = \frac{n'}{\varphi(n')}$, where $n'$ is the product of the distinct primes dividing $n$~\cite[(2.7), p.~362]{Cho+07}.
\end{Proposition}

\begin{Proposition}\label{prop:MP}
Robin's inequality holds for every integer $n$ with $5040 < n \leq 10^{10^{13.11485}}$~\cite[Theorem~5]{PM21}.
\end{Proposition}

A natural number $n$ is \emph{superabundant} if $I(m) < I(n)$ for every $m < n$, and \emph{colossally abundant} if there is $\varepsilon > 0$ with $\frac{\sigma(m)}{m^{1+\varepsilon}} \leq \frac{\sigma(n)}{n^{1+\varepsilon}}$ for every $m \geq 1$~\cite{AE44}; such a number $\varepsilon$ is called a \emph{parameter} of $n$. Every colossally abundant number is superabundant~\cite{AE44}.

\begin{Proposition}\label{prop:HR}
If $n$ is superabundant with largest prime factor $p_{k}$, then $n = \prod_{i=1}^{k} p_{i}^{a_{i}}$ with $a_{1} \geq a_{2} \geq \cdots \geq a_{k} \geq 1$~\cite[Theorem~1, p.~450]{AE44}.
\end{Proposition}

\begin{Proposition}\label{prop:AF09}
If $n > 5040$ is the smallest integer such that Robin's inequality does not hold for $n$, then $n$ is superabundant~\cite[Theorem~3, p.~273]{AF09}.
\end{Proposition}

\begin{Proposition}\label{prop:infCA}
If the Riemann Hypothesis is false, then Robin's inequality fails for infinitely many colossally abundant numbers~\cite[Section~4, Proposition~1]{Rob84}.
\end{Proposition}

\subsection{Nicolas' Criterion}

\begin{Proposition}\label{prop:Nic83}
If the Riemann Hypothesis is true, then $c(x) > 0$ for every $x \geq 2$. If the Riemann Hypothesis is false, then there is $b$ with $0 < b < \frac{1}{2}$ such that $c(x) = \Omega_{\pm}(x^{-b})$; more precisely, this holds for every $b$ with $1 - \Theta < b < \frac{1}{2}$, where $\Theta$ is the supremum of the real parts of the zeros of the Riemann zeta function~\cite[Theorem~3~(b), (c)]{Nic83}, see also~\cite{Nic12}.
\end{Proposition}

In~\cite{Nic83, Nic12} the statement is given for $\log f(x) = -c(x)$, where $f(x) = e^{\gamma} \cdot \log\theta(x) \cdot \prod_{p \leq x} \left(1 - \frac{1}{p}\right)$. Put
\[
\tau = 2 + \gamma - \log(4\pi) = 0.0461914\ldots, \qquad S_{1}(x) = \sum_{\rho} \frac{x^{\rho - 1}}{\rho (1 - \rho)},
\]
where $\rho$ runs over the nontrivial zeros of the Riemann zeta function~\cite[(1.3), (1.5)]{Nic22}.

\begin{Proposition}\label{prop:NicRH}
Assume the Riemann Hypothesis. Then $|S_{1}(x)| \leq \frac{\tau}{\sqrt{x}}$ for $x > 1$~\cite[(1.4)]{Nic22}, and for $x \geq 10^{9}$~\cite[(2.16)]{Nic12}, \cite[(1.11)]{Nic22},
\[
\frac{0.055}{\sqrt{x} \log^{2} x} \leq -c(x) + \frac{2}{\sqrt{x} \log x} + \frac{S_{1}(x)}{\log x} \leq \frac{2.062}{\sqrt{x} \log^{2} x}.
\]
Consequently $c(x) < \frac{2 + \tau}{\sqrt{x} \log x} < \frac{2.0462}{\sqrt{x} \log x}$ for every $x \geq 10^{9}$.
\end{Proposition}

\begin{proof}
The left inequality gives $c(x) \leq \frac{2}{\sqrt{x} \log x} + \frac{S_{1}(x)}{\log x} - \frac{0.055}{\sqrt{x} \log^{2} x} < \frac{2 + \tau}{\sqrt{x} \log x}$, and $2 + \tau < 2.0462$.
\end{proof}

\subsection{Explicit Estimates for Primes}

\begin{Proposition}\label{prop:Buthe}
The following hold.
\begin{enumerate}
\item[(a)] $\theta(x) < x$ for $0 < x \leq 10^{19}$, and $\theta(x) > x - 1.94 \sqrt{x}$ for $1427 < x \leq 10^{19}$~\cite[Theorem~2]{But18}, see also~\cite[(2.1), (2.2)]{Nic22}.
\item[(b)] $|\theta(x) - x| < \frac{x}{\log^{3} x}$ for $x \geq 89{,}967{,}803$~\cite[Theorem~4.2]{Dus18}.
\item[(c)] For every $x \geq 89{,}693$ there is a prime $p$ with $x < p \leq x \cdot \left(1 + \frac{1}{\log^{3} x}\right)$~\cite[Proposition~5.4]{Dus18}.
\item[(d)] $\theta(x) \geq 0.945 \cdot x$ for $x \geq 853$~\cite[Theorem~10]{RS62}, and $\pi(x) < \frac{1.26 \cdot x}{\log x}$ for $x > 1$~\cite[(3.6)]{RS62}, where $\pi(x)$ is the number of primes $p \leq x$.
\item[(e)] $\sum_{p \geq x} \frac{1}{p^{3}} \leq \frac{0.086}{x^{2}}$ for $x \geq 1418$~\cite[(2.15)]{Nic22}.
\item[(f)] For $x \geq 46{,}909{,}038$~\cite[Proposition~6.1]{Axl18},
\[
\prod_{p \leq x} \frac{p}{p-1} < e^{\gamma} \cdot \log x \cdot \left(1 - \varepsilon(\log x)\right)^{-1}, \qquad \varepsilon(P) = \frac{1}{20 P^{3}} + \frac{3}{16 P^{4}}.
\]
\end{enumerate}
\end{Proposition}

\begin{Lemma}\label{lem:theta}
The following hold.
\begin{enumerate}
\item[(a)] $\theta(t) < 1.000012 \cdot t$ for every $t > 0$.
\item[(b)] Let $\lambda \geq 31$. Then $|\theta(t) - t| \leq \frac{0.022}{\lambda} \cdot t$ for every $t \geq 1.39838 \cdot e^{\lambda/2}$.
\end{enumerate}
\end{Lemma}

\begin{proof}
(a) For $t \leq 10^{19}$ this is Proposition~\ref{prop:Buthe}~(a); for $t > 10^{19}$, Proposition~\ref{prop:Buthe}~(b) gives $\theta(t) < t \cdot \left(1 + \frac{1}{\log^{3}(10^{19})}\right) < 1.000012 \cdot t$.

(b) Let $t \geq 1.39838 \cdot e^{\lambda/2}$. If $t \leq 10^{19}$, Proposition~\ref{prop:Buthe}~(a) gives $|\theta(t) - t| < \frac{1.94}{\sqrt{t}} \cdot t$ and $\sqrt{t} \geq 1.18253 \cdot e^{\lambda/4}$, so $\lambda \cdot \frac{|\theta(t) - t|}{t} < \frac{1.94 \cdot \lambda \cdot e^{-\lambda/4}}{1.18253}$; the right-hand side is decreasing for $\lambda \geq 4$, and is less than $0.022$ at $\lambda = 31$. If $t > 10^{19}$, Proposition~\ref{prop:Buthe}~(b) gives $\lambda \cdot \frac{|\theta(t) - t|}{t} < \frac{\lambda}{\log^{3} t}$ with $\log t > \max\left(\log(10^{19}), \frac{\lambda}{2}\right)$. If $\lambda \leq 2 \log(10^{19})$, this is at most $\frac{2 \log(10^{19})}{\log^{3}(10^{19})} < 0.022$, and otherwise it is at most $\frac{8}{\lambda^{2}} < \frac{8}{31^{2}} < 0.022$.
\end{proof}

\begin{Lemma}\label{lem:tail}
Let $y > 1$ and $0 \leq \delta < 1$ be such that $|\theta(t) - t| \leq \delta t$ for every $t \geq y$. Put $A_{j} = \frac{1}{y \log^{j} y}$. Then
\[
(1 - 3\delta) \cdot A_{1} - A_{2} \leq \sum_{p > y} \frac{1}{p^{2}} \leq (1 + 3\delta) \cdot A_{1} - (1 + \delta) \cdot A_{2} + 2 (1 + \delta) \cdot A_{3}.
\]
\end{Lemma}

\begin{proof}
Put $J_{j} = \int_{y}^{\infty} \frac{dt}{t^{2} \log^{j} t}$. Since $\frac{d}{dt}\left(-\frac{1}{t \log^{j} t}\right) = \frac{1}{t^{2} \log^{j} t} + \frac{j}{t^{2} \log^{j+1} t}$, we have $J_{j} = A_{j} - j J_{j+1}$, hence $J_{1} = A_{1} - J_{2}$, $J_{2} = A_{2} - 2 J_{3}$, and $0 < J_{j} \leq A_{j}$. By Stieltjes integration,
\[
\sum_{p > y} \frac{1}{p^{2}} = \int_{y}^{\infty} \frac{d\theta(t)}{t^{2} \log t} = -\frac{\theta(y)}{y^{2} \log y} + \int_{y}^{\infty} \theta(t) \cdot \frac{2 \log t + 1}{t^{3} \log^{2} t} \, dt,
\]
and $\int_{y}^{\infty} \frac{2 \log t + 1}{t^{2} \log^{2} t} \, dt = 2 J_{1} + J_{2} = 2 A_{1} - J_{2}$. Using $(1 - \delta) t \leq \theta(t) \leq (1 + \delta) t$ for $t \geq y$, the sum is at least $-(1 + \delta) A_{1} + (1 - \delta)(2 A_{1} - A_{2}) \geq (1 - 3\delta) A_{1} - A_{2}$, and at most $-(1 - \delta) A_{1} + (1 + \delta)(2 A_{1} - A_{2} + 2 A_{3})$, using $J_{2} \geq A_{2} - 2 A_{3}$.
\end{proof}


\section{Colossally Abundant Numbers}\label{sec:CA}

\subsection{The Structure of Colossally Abundant Numbers}

We recall the description given by Nicolas~\cite[Section~4]{Nic22}, which goes back to Alaoglu and Erd\H{o}s~\cite{AE44} and Robin~\cite{Rob84}. For real $t > 1$ and an integer $j \geq 1$ put
\[
F(t, j) = \frac{\log\left(1 + \frac{1}{t + t^{2} + \cdots + t^{j}}\right)}{\log t},
\]
which is decreasing in $t$. Let $N$ be a colossally abundant number and $\kappa$ its largest parameter. The number $\kappa$ determines a sequence of real numbers $\xi = \xi_{1}, \xi_{2}, \xi_{3}, \ldots$, which are the thresholds at which the exponent of a prime changes (Proposition~\ref{prop:CAstruct}~(a)): $\xi = \xi(N) > 1$ is defined by $F(\xi, 1) = \kappa$, and $\xi_{j} = \xi_{j}(N)$ for $j \geq 2$ by $F(\xi_{j}, j) = \kappa$, with $\xi_{1} = \xi$; $K$ is the largest $j$ with $\xi_{j} \geq 2$~\cite[Definition~4.3]{Nic22}. Put $N_{\kappa} = \prod_{j=1}^{K} \prod_{\xi_{j+1} < p \leq \xi_{j}} p^{j}$. Throughout, the letter $\xi$ without index denotes $\xi_{1} = \xi(N)$, and the other terms of the sequence always carry their index $j \geq 2$. The numbers $N$ and $N_{\kappa}$ have the same largest parameter $\kappa$, hence the same numbers $\xi$, $\xi_{j}$ and $K$; they need not be equal, and by Proposition~\ref{prop:CAstruct}~(a) and~(b) below, $N$ divides $N_{\kappa}$ and $\frac{N_{\kappa}}{N} \leq \xi$. The exponents of the primes are described for $N_{\kappa}$, and the results are stated for $N$.

\begin{Proposition}\label{prop:CAstruct}
With this notation, the following hold.
\begin{enumerate}
\item[(a)] $N_{\kappa}$ is colossally abundant with largest parameter $\kappa$, and $N$ divides $N_{\kappa}$; every prime dividing $N$ is at most $\xi$, and a prime $p \leq \xi$ has exponent $j$ in $N_{\kappa}$ if $\xi_{j+1} < p \leq \xi_{j}$~\cite[(4.11), Proposition~4.2, Lemma~4.4]{Nic22}, \cite[Theorem~10]{AE44}.
\item[(b)] $\sum_{j=1}^{K} \theta(\xi_{j}) - \log \xi \leq \log N \leq \sum_{j=1}^{K} \theta(\xi_{j})$, and $\frac{\xi}{\xi + 1} \cdot I(N_{\kappa}) \leq I(N) \leq I(N_{\kappa})$, where
\[
I(N_{\kappa}) = \prod_{j=1}^{K} \prod_{\xi_{j+1} < p \leq \xi_{j}} \frac{1 - p^{-(j+1)}}{1 - p^{-1}}
\]
\cite[Proposition~4.5]{Nic22}.
\item[(c)] $\xi^{1/j} \leq \xi_{j} \leq (j \xi)^{1/j}$ for every $j \geq 2$~\cite[(4.26)]{Nic22}.
\item[(d)] $\sqrt{2 \xi} \cdot \left(1 - \frac{\log 2}{2 \log \xi}\right) \leq \xi_{2}$ for $\xi \geq 1530$~\cite[p.~190]{Rob84}, \cite[(4.28)]{Nic22}, and $\xi_{2} \leq \sqrt{2 \xi} \cdot \left(1 - \frac{0.323}{\log \xi}\right)$ for $\xi \geq 10^{9}$~\cite[(4.29)]{Nic22}.
\item[(e)] If $\xi > 10^{9} + 7$, then $\sum_{j=3}^{K} \xi_{j} \leq 1.9769 \cdot \xi^{1/3}$~\cite[Lemmas~4.8--4.10]{Nic22}.
\item[(f)] For every integer $m \geq 2$ there are two consecutive colossally abundant numbers $N' < N$ with $\frac{N}{\xi(N)} \leq N' < m \leq N$~\cite[Proposition~4.6]{Nic22}.
\item[(g)] If $3 \leq N' < N$ are consecutive colossally abundant numbers and $N' \leq m \leq N$, then
\[
\frac{I(m)}{\log\log m} \leq \max\left\{\frac{I(N')}{\log\log N'}, \frac{I(N)}{\log\log N}\right\}
\]
\cite[Proposition~1]{Rob84}, see also~\cite{NY14}.
\end{enumerate}
\end{Proposition}

In (e), Nicolas states~\cite[Lemma~4.10]{Nic22} for $N \geq N^{(0)}$, where $N^{(0)}$ is the colossally abundant number with $\xi(N^{(0)}) = 10^{9} + 7$. If $\xi > 10^{9} + 7$, then $\kappa < F(10^{9} + 7, 1)$, and since the parameters of colossally abundant numbers decrease as the numbers increase~\cite[(4.4)]{Nic22}, we have $N > N^{(0)}$, so (e) applies.

\subsection{Three Estimates}

Throughout this subsection, $N$ is a colossally abundant number with $\lambda = \log \xi \geq 31$, where $\xi = \xi(N)$, and we put
\[
M_{\xi} = \frac{\sqrt{2}}{\sqrt{\xi} \cdot \lambda}, \qquad L(t) = \log\log t, \qquad S_{2} = \sum_{\xi_{2} < p \leq \xi} \frac{1}{p^{2}}.
\]
The proof of Theorem~\ref{thm:main} rests on three estimates, each with main term $M_{\xi}$ or a multiple of it. Lemma~\ref{lem:S2} estimates $S_{2}$: by Lemma~\ref{lem:tail}, $S_{2}$ has the main term $\frac{1}{\xi_{2} \log \xi_{2}}$, and $\sqrt{2 \xi} \cdot \frac{\lambda}{2} = \frac{1}{M_{\xi}}$. Lemma~\ref{lem:T1} estimates $L(\log N) - L(\theta(\xi))$: by the mean value theorem this difference has the main term $\frac{\log N - \theta(\xi)}{\xi \lambda}$, where $\log N - \theta(\xi)$ has the main term $\theta(\xi_{2})$, which is $\sqrt{2 \xi}$ up to a factor $1 + O\left(\frac{1}{\lambda}\right)$, and $\frac{\sqrt{2 \xi}}{\xi \lambda} = M_{\xi}$. Lemma~\ref{lem:IN} shows that $\log I(N)$ is $\sum_{p \leq q} \log \frac{p}{p-1} - S_{2}$ up to a term of smaller order. The three lemmas give $\Delta(N) - c(q) = -2 M_{\xi}$ up to terms of the form $\frac{C \cdot M_{\xi}}{\lambda}$, and the decimal constants in their statements are the values of $C$ obtained for $\lambda \geq 31$; these constants are verified in Section~\ref{sec:computation} (Table~\ref{tab:part2}).

By Proposition~\ref{prop:CAstruct}~(d), and since $1 - \frac{\log 2}{2 \cdot 31} > 0.98882$ and $\sqrt{2} \cdot 0.98882 > 1.39838$,
\begin{equation}\label{eq:xi2}
\xi_{2}^{-} := \sqrt{2 \xi} \cdot \left(1 - \frac{\log 2}{2 \lambda}\right) \leq \xi_{2} \leq \xi_{2}^{+} := \sqrt{2 \xi} \cdot \left(1 - \frac{0.323}{\lambda}\right), \qquad \xi_{2} \geq 1.39838 \cdot e^{\lambda/2},
\end{equation}
so Lemma~\ref{lem:theta}~(b) applies to every $t \geq \xi_{2}$ with $\delta = \frac{0.022}{\lambda}$. Table~\ref{tab:notation} collects the notation of this section. Here $\xi_{2}^{-}$ and $\xi_{2}^{+}$ are the lower and the upper bound for $\xi_{2}$ of Proposition~\ref{prop:CAstruct}~(d); they are used only through \eqref{eq:xi2}. For $\ell = \log \xi_{2}$ we have $\ell \leq \frac{1}{2}(\lambda + \log 2)$ by $\xi_{2} \leq \sqrt{2 \xi}$, and since $-\log\left(1 - \frac{\log 2}{2 \cdot 31}\right) < 0.011306$, also $\ell \geq \frac{1}{2}(\lambda + \log 2) - 0.011306$, so that
\begin{equation}\label{eq:ell}
\frac{\lambda}{2} \cdot \left(1 + \frac{0.670535}{\lambda}\right) \leq \ell = \log \xi_{2} \leq \frac{\lambda}{2} \cdot \left(1 + \frac{\log 2}{\lambda}\right).
\end{equation}

\begin{table}[htbp]
\caption{Notation of Section~\ref{sec:CA}.\label{tab:notation}}
\centering
\begin{tabular}{lp{0.7\textwidth}}
\toprule
\textbf{Symbol} & \textbf{Meaning} \\
\midrule
$\kappa$ & largest parameter of the colossally abundant number $N$ \\
$\xi = \xi_{1}$, $\xi_{j}$ & real numbers with $F(\xi_{j}, j) = \kappa$; a prime $p$ with $\xi_{j+1} < p \leq \xi_{j}$ has exponent $j$ in $N_{\kappa}$ \\
$K$ & largest $j$ with $\xi_{j} \geq 2$ \\
$N_{\kappa}$ & colossally abundant number $\prod_{j=1}^{K} \prod_{\xi_{j+1} < p \leq \xi_{j}} p^{j}$, a multiple of $N$ \\
$q$, $u$ & largest prime with $q \leq \xi$, and $u = \log q$ \\
$\lambda$ & $\log \xi$ \\
$M_{\xi}$, $M_{q}$ & $\frac{\sqrt{2}}{\sqrt{\xi} \cdot \lambda}$ and $\frac{\sqrt{2}}{\sqrt{q} \cdot u}$ \\
$L(t)$ & $\log\log t$ \\
$S_{2}$ & $\sum_{\xi_{2} < p \leq \xi} \frac{1}{p^{2}}$ \\
$D$ & $\log N - \theta(\xi)$ \\
$A_{j}$ & $\frac{1}{y \log^{j} y}$ (Lemma~\ref{lem:tail}), with $y = \xi_{2}$ and $y = \xi$ in the proof of Lemma~\ref{lem:S2} \\
\bottomrule
\end{tabular}
\end{table}

\begin{Lemma}\label{lem:S2}
$M_{\xi} \cdot \left(1 - \frac{2.43616}{\lambda}\right) \leq S_{2} \leq M_{\xi} \cdot \left(1 - \frac{1.920374}{\lambda}\right)$.
\end{Lemma}

\begin{proof}
Put $\ell = \log \xi_{2}$ and $A_{j} = \frac{1}{\xi_{2} \ell^{j}}$. Since $t \mapsto t \log t$ is increasing, the bounds \eqref{eq:xi2} on $\xi_{2}$ and \eqref{eq:ell} on $\ell$ give
\[
A_{1} \geq \frac{M_{\xi}}{\left(1 - \frac{0.323}{\lambda}\right)\left(1 + \frac{\log 2}{\lambda}\right)} \geq \frac{M_{\xi}}{1 + \frac{0.370148}{\lambda}} \geq M_{\xi} \cdot \left(1 - \frac{0.370148}{\lambda}\right)
\]
and, since $\left(1 - \frac{\log 2}{2 \lambda}\right)\left(1 + \frac{0.670535}{\lambda}\right) \geq 1 + \frac{0.316464}{\lambda}$ for $\lambda \geq 31$,
\[
A_{1} \leq \frac{M_{\xi}}{1 + \frac{0.316464}{\lambda}} \leq M_{\xi} \cdot \left(1 - \frac{0.316464}{\lambda} + \frac{0.316464^{2}}{\lambda^{2}}\right) \leq M_{\xi} \cdot \left(1 - \frac{0.313233}{\lambda}\right).
\]
Since $\frac{\lambda}{2} \leq \ell \leq \frac{\lambda}{2}\left(1 + \frac{\log 2}{\lambda}\right)$, we get $A_{2} = \frac{A_{1}}{\ell} \leq \frac{2 M_{\xi}}{\lambda}$, $A_{3} = \frac{A_{2}}{\ell} \leq \frac{4 M_{\xi}}{\lambda^{2}}$ and
\[
A_{2} \geq \frac{2 M_{\xi}}{\lambda} \cdot \frac{1 - \frac{0.370148}{\lambda}}{1 + \frac{\log 2}{\lambda}} \geq \frac{2 M_{\xi}}{\lambda} \cdot \left(1 - \frac{1.063296}{31}\right) > \frac{1.9314 \cdot M_{\xi}}{\lambda}.
\]
By Lemma~\ref{lem:tail} with $y = \xi_{2}$ and $3\delta = \frac{0.066}{\lambda}$,
\[
\sum_{p > \xi_{2}} \frac{1}{p^{2}} \geq \left(1 - \frac{0.066}{\lambda}\right)\left(1 - \frac{0.370148}{\lambda}\right) M_{\xi} - \frac{2 M_{\xi}}{\lambda} \geq M_{\xi} \cdot \left(1 - \frac{2.436148}{\lambda}\right)
\]
and
\[
\sum_{p > \xi_{2}} \frac{1}{p^{2}} \leq \left(1 + \frac{0.066}{\lambda}\right)\left(1 - \frac{0.313233}{\lambda}\right) M_{\xi} - \frac{1.9314 \cdot M_{\xi}}{\lambda} + \frac{8.006 \cdot M_{\xi}}{\lambda^{2}} \leq M_{\xi} \cdot \left(1 - \frac{1.920374}{\lambda}\right),
\]
where we used $2 (1 + \delta) \cdot 4 < 8.006$ and $\frac{8.006}{\lambda} \leq \frac{8.006}{31} < 0.258259$. By Lemma~\ref{lem:tail} with $y = \xi$, using $-(1+\delta) A_{2}(\xi) + 2(1+\delta) A_{3}(\xi) \leq 0$,
\[
0 \leq \sum_{p > \xi} \frac{1}{p^{2}} \leq \frac{1.0022}{\xi \lambda} = \frac{1.0022}{\sqrt{2} \cdot \sqrt{\xi}} \cdot M_{\xi} \leq \frac{1.0022 \cdot 31 \cdot e^{-31/2}}{\sqrt{2}} \cdot \frac{M_{\xi}}{\lambda} < \frac{4.08 \cdot 10^{-6} \cdot M_{\xi}}{\lambda},
\]
because $\lambda e^{-\lambda/2}$ is decreasing for $\lambda \geq 2$. Since $S_{2} = \sum_{p > \xi_{2}} \frac{1}{p^{2}} - \sum_{p > \xi} \frac{1}{p^{2}}$, the claim follows.
\end{proof}

\begin{Lemma}\label{lem:T1}
$M_{\xi} \cdot \left(1 - \frac{0.369659}{\lambda}\right) \leq L(\log N) - L(\theta(\xi)) \leq M_{\xi} \cdot \left(1 - \frac{0.05272}{\lambda}\right)$.
\end{Lemma}

\begin{proof}
Put $D = \log N - \theta(\xi)$. By Proposition~\ref{prop:CAstruct}~(c), $\xi_{3} \geq \xi^{1/3} \geq e^{31/3} > 853$, so $K \geq 3$, and by Proposition~\ref{prop:Buthe}~(d), $\theta(\xi_{3}) \geq 0.945 \cdot \xi^{1/3} > \lambda$, because $0.945 \cdot e^{s/3} > s$ for $s \geq 31$. Proposition~\ref{prop:CAstruct}~(b) and~(e) and Lemma~\ref{lem:theta} then give
\[
\theta(\xi_{2}) \leq D \leq \theta(\xi_{2}) + 1.000012 \cdot 1.9769 \cdot \xi^{1/3}.
\]
By \eqref{eq:xi2} and Lemma~\ref{lem:theta}~(b),
\[
\theta(\xi_{2}) \geq \left(1 - \frac{0.022}{\lambda}\right)\left(1 - \frac{\log 2}{2 \lambda}\right) \sqrt{2 \xi} \geq \left(1 - \frac{0.368574}{\lambda}\right) \sqrt{2 \xi}
\]
and
\[
\theta(\xi_{2}) \leq \left(1 + \frac{0.022}{\lambda}\right)\left(1 - \frac{0.323}{\lambda}\right) \sqrt{2 \xi} \leq \left(1 - \frac{0.301}{\lambda}\right) \sqrt{2 \xi}.
\]
Moreover
\[
\frac{1.000012 \cdot 1.9769 \cdot \xi^{1/3}}{\sqrt{2 \xi}} \leq 1.397905 \cdot e^{-\lambda/6} \leq \frac{1.397905 \cdot 31 \cdot e^{-31/6}}{\lambda} < \frac{0.24717}{\lambda},
\]
because $\lambda e^{-\lambda/6}$ is decreasing for $\lambda \geq 6$. Hence
\[
\left(1 - \frac{0.368574}{\lambda}\right) \sqrt{2 \xi} \leq D \leq \left(1 - \frac{0.0538}{\lambda}\right) \sqrt{2 \xi}.
\]
By Proposition~\ref{prop:Buthe}~(b), $\xi \cdot (1 - \lambda^{-3}) < \theta(\xi) < \xi \cdot (1 + \lambda^{-3})$. Hence $\log N = \theta(\xi) + D \leq \xi \cdot \left(1 + \lambda^{-3} + \sqrt{2} e^{-\lambda/2}\right) \leq \xi \cdot \left(1 + \frac{0.0010488}{\lambda}\right)$, so that $\log\log N \leq \lambda + \frac{0.0010488}{\lambda} \leq \lambda \cdot \left(1 + \frac{0.0000339}{\lambda}\right)$ and
\[
\log N \cdot \log\log N \leq \xi \lambda \cdot \left(1 + \frac{0.001085}{\lambda}\right).
\]
Also $\log\theta(\xi) \geq \lambda + \log(1 - \lambda^{-3}) \geq \lambda - 1.0001 \lambda^{-3}$, so that
\[
\theta(\xi) \cdot \log\theta(\xi) \geq \xi \lambda \cdot (1 - \lambda^{-3})(1 - 1.0001 \lambda^{-4}) \geq \xi \lambda \cdot \left(1 - \frac{0.00108}{\lambda}\right).
\]
Since $L'(t) = \frac{1}{t \log t}$ is decreasing for $t > 1$, the mean value theorem gives
\[
\frac{D}{\log N \cdot \log\log N} \leq L(\log N) - L(\theta(\xi)) \leq \frac{D}{\theta(\xi) \cdot \log\theta(\xi)}.
\]
With $\frac{\sqrt{2 \xi}}{\xi \lambda} = M_{\xi}$, the lower bound is at least $M_{\xi} \cdot \frac{1 - 0.368574/\lambda}{1 + 0.001085/\lambda} \geq M_{\xi} \cdot \left(1 - \frac{0.369659}{\lambda}\right)$, and the upper bound is at most $M_{\xi} \cdot \frac{1 - 0.0538/\lambda}{1 - 0.00108/\lambda} \leq M_{\xi} \cdot \left(1 - \frac{0.05272}{\lambda}\right)$.
\end{proof}

\begin{Lemma}\label{lem:IN}
Let $q$ be the largest prime with $q \leq \xi$. Then
\[
\sum_{p \leq q} \log \frac{p}{p-1} - S_{2} - \frac{1.0156 \cdot M_{\xi}}{\lambda} \leq \log I(N) \leq \sum_{p \leq q} \log \frac{p}{p-1} - S_{2}.
\]
\end{Lemma}

\begin{proof}
For $p \leq \xi$ let $v_{p}$ be the exponent of $p$ in $N_{\kappa}$. By Proposition~\ref{prop:CAstruct}~(a) and~(b), the primes $p \leq \xi$ are the primes $p \leq q$, and
\[
\log I(N_{\kappa}) = \sum_{p \leq q} \log \frac{p}{p-1} + \sum_{p \leq q} \log\left(1 - p^{-(v_{p}+1)}\right).
\]
Every term of the second sum is negative, and $v_{p} = 1$ for $\xi_{2} < p \leq \xi$; since $\log(1 - u) \leq -u$, the second sum is at most $-S_{2}$, and the upper bound follows from $I(N) \leq I(N_{\kappa})$.

For the lower bound we split the second sum into three parts. For $\xi_{2} < p \leq \xi$, $-\log(1 - p^{-2}) \leq \frac{p^{-2}}{1 - \xi_{2}^{-2}}$, so this part is at least $-S_{2} - 2 \xi_{2}^{-2} S_{2}$. For $\xi_{3} < p \leq \xi_{2}$, $v_{p} = 2$, and by Proposition~\ref{prop:Buthe}~(e), since $\xi_{3} > 1418$, this part is at least $-\frac{1}{1 - \xi_{3}^{-3}} \cdot \frac{0.086}{\xi_{3}^{2}} \geq -0.0861 \cdot \xi^{-2/3}$. For $p \leq \xi_{3}$, if $\xi_{j+1} < p \leq \xi_{j}$ with $j \geq 3$, then $p^{j+1} > \xi_{j+1}^{j+1} \geq \xi$ by Proposition~\ref{prop:CAstruct}~(c), so $-\log(1 - p^{-(j+1)}) \leq \frac{1}{\xi - 1}$; by Proposition~\ref{prop:Buthe}~(d) and Proposition~\ref{prop:CAstruct}~(c), the number of such primes is at most $\pi\left((3 \xi)^{1/3}\right) < \frac{3 \cdot 1.26 \cdot 3^{1/3} \cdot \xi^{1/3}}{\lambda} < \frac{5.4518 \cdot \xi^{1/3}}{\lambda}$, so this part is at least $-\frac{5.4518}{31} \cdot \frac{\xi^{1/3}}{\xi - 1} \geq -0.17587 \cdot \xi^{-2/3}$. Together with $I(N) \geq \frac{\xi}{\xi + 1} I(N_{\kappa})$ and $\log\left(1 + \frac{1}{\xi}\right) \leq \frac{1}{\xi} \leq e^{-31/3} \cdot \xi^{-2/3}$,
\[
\log I(N) \geq \sum_{p \leq q} \log \frac{p}{p-1} - S_{2} - 2 \xi_{2}^{-2} S_{2} - 0.26201 \cdot \xi^{-2/3}.
\]
Finally $\xi^{-2/3} = \frac{\lambda^{2} e^{-\lambda/6}}{\sqrt{2}} \cdot \frac{M_{\xi}}{\lambda}$, and $\lambda^{2} e^{-\lambda/6}$ is decreasing for $\lambda \geq 12$, so $0.26201 \cdot \xi^{-2/3} \leq \frac{0.26201 \cdot 31^{2} \cdot e^{-31/6}}{\sqrt{2}} \cdot \frac{M_{\xi}}{\lambda} < \frac{1.0155 \cdot M_{\xi}}{\lambda}$, while $2 \xi_{2}^{-2} S_{2} \leq 2 \xi_{2}^{-2} M_{\xi} < \frac{10^{-4} \cdot M_{\xi}}{\lambda}$ by Lemma~\ref{lem:S2} and \eqref{eq:xi2}.
\end{proof}

Table~\ref{tab:IN} summarizes the proof of Lemma~\ref{lem:IN}: it lists the four terms of $\log I(N) - \sum_{p \leq q} \log \frac{p}{p-1}$, according to the exponent $v_{p}$ of the prime $p$ in $N_{\kappa}$, with the bounds obtained for each of them.

\begin{table}[htbp]
\caption{The terms of $\log I(N) - \sum_{p \leq q} \log \frac{p}{p-1}$ in the proof of Lemma~\ref{lem:IN}.\label{tab:IN}}
\centering
\begin{tabular}{llll}
\toprule
\textbf{Primes} & \textbf{Term} & \textbf{Upper bound} & \textbf{Lower bound} \\
\midrule
$\xi_{2} < p \leq \xi$ ($v_{p} = 1$) & $\sum \log\left(1 - p^{-2}\right)$ & $-S_{2}$ & $-S_{2} - 2 \xi_{2}^{-2} S_{2}$ \\
$\xi_{3} < p \leq \xi_{2}$ ($v_{p} = 2$) & $\sum \log\left(1 - p^{-3}\right)$ & $0$ & $-0.0861 \cdot \xi^{-2/3}$ \\
$p \leq \xi_{3}$ ($v_{p} \geq 3$) & $\sum \log\left(1 - p^{-(v_{p}+1)}\right)$ & $0$ & $-0.17587 \cdot \xi^{-2/3}$ \\
all $p \leq \xi$ & $\log I(N) - \log I(N_{\kappa})$ & $0$ & $-e^{-31/3} \cdot \xi^{-2/3}$ \\
\midrule
Total & & $-S_{2}$ & $-S_{2} - \frac{1.0156 \cdot M_{\xi}}{\lambda}$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Proof of Theorem~\ref{thm:main}}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Put $\xi = \xi(N)$, $\lambda = \log \xi$ and $u = \log q \geq 31$, so that $\lambda \geq u \geq 31$. Since $q \leq \xi$ and the primes $p \leq \xi$ are the primes $p \leq q$, we have $\theta(\xi) = \theta(q)$ and
\[
\Delta(N) - c(q) = \left(\log I(N) - \sum_{p \leq q} \log \frac{p}{p-1}\right) - \left(L(\log N) - L(\theta(\xi))\right).
\]
By Lemmas~\ref{lem:S2}, \ref{lem:T1} and~\ref{lem:IN},
\[
-M_{\xi} \cdot \left(2 - \frac{1.973094 - 1.0156}{\lambda}\right) \leq \Delta(N) - c(q) \leq -M_{\xi} \cdot \left(2 - \frac{0.369659 + 2.43616}{\lambda}\right),
\]
that is, $-M_{\xi} \cdot \left(2 - \frac{0.957494}{\lambda}\right) \leq \Delta(N) - c(q) \leq -M_{\xi} \cdot \left(2 - \frac{2.805819}{\lambda}\right)$. Put $M_{q} = \frac{\sqrt{2}}{\sqrt{q} \cdot u}$. The prime following $q$ exceeds $\xi$, so by Proposition~\ref{prop:Buthe}~(c), $\xi < q \cdot (1 + u^{-3})$ and $\lambda < u + u^{-3}$. Hence $M_{\xi} \leq M_{q}$, $\frac{1}{\lambda} \geq \frac{1 - u^{-4}}{u}$, and
\[
\frac{M_{\xi}}{M_{q}} \geq \frac{1}{(1 + u^{-3})^{1/2} (1 + u^{-4})} \geq 1 - \frac{u^{-2}/2 + u^{-3}}{u} \geq 1 - \frac{0.000554}{u}.
\]
Therefore
\[
\Delta(N) - c(q) \geq -M_{q} \cdot \left(2 - \frac{0.957494 \cdot (1 - 31^{-4})}{u}\right) \geq -M_{q} \cdot \left(2 - \frac{0.9574}{u}\right)
\]
and
\[
\Delta(N) - c(q) \leq -M_{q} \cdot \left(1 - \frac{0.000554}{u}\right)\left(2 - \frac{2.805819}{u}\right) \leq -M_{q} \cdot \left(2 - \frac{2.8070}{u}\right).
\]
Since $2 M_{q} = \frac{2\sqrt{2}}{\sqrt{q} \log q}$, $0.9574 \cdot \sqrt{2} > 1.353$ and $2.8070 \cdot \sqrt{2} < 3.970$, the theorem follows.
\end{proof}

In the notation of the proof, Theorem~\ref{thm:main} is the pair of inequalities
\begin{equation}\label{eq:main}
c(q) - \frac{2\sqrt{2}}{\sqrt{q} \log q} \left(1 - \frac{0.4787}{\log q}\right) \leq \Delta(N) \leq c(q) - \frac{2\sqrt{2}}{\sqrt{q} \log q} \left(1 - \frac{1.4035}{\log q}\right).
\end{equation}

\begin{Remark}\label{rem:origin}
The decomposition of $\Delta(N) - c(q)$ used in the proof of Theorem~\ref{thm:main} follows Nicolas' proof of~\cite[Proposition~5.1]{Nic22}, in which $\log(\sigma(N)/N)$ is written as $U = U_{1} + U_{2} + U_{3} - U_{4} - U_{5}$~\cite[(5.4)]{Nic22}, with $-U_{5} = \sum_{p \leq \xi} \log \frac{p}{p-1}$ the Mertens product; a comparison of $\sigma(N)/N$ with this product for colossally abundant numbers $N$ also underlies Robin's proof of Proposition~\ref{prop:infCA}~\cite[Section~4]{Rob84}. In~\cite[Proposition~5.1]{Nic22} the Mertens product is evaluated under RH by~\cite[(2.16)]{Nic12}, that is, by Proposition~\ref{prop:NicRH}. In Theorem~\ref{thm:main} it is kept in the form $c(q) + \gamma + \log\log\theta(q)$, so that no hypothesis on the zeros of the Riemann zeta function is used, and the remaining terms are bounded from above and from below with explicit constants for every colossally abundant number with $\log q \geq 31$. The estimate of the Mertens product that does not assume RH, Proposition~\ref{prop:Buthe}~(f), is an upper bound with the factor $(1 - \varepsilon(\log x))^{-1}$, where $\varepsilon(\log x) > \frac{1}{20 \log^{3} x}$, whereas the terms compared in Theorem~\ref{thm:main} are of order $\frac{1}{\sqrt{q} \log q}$; in this paper it is used only in Lemmas~\ref{lem:Pboot} and~\ref{lem:LlogL}. Under RH, \cite{Nic22} contains a comparison of the same form as Theorem~\ref{thm:main}, with $\xi = \xi(N)$ in place of $q$: for $\xi \geq 10^{9} + 7$, the estimates~\cite[(5.5)--(5.8), (4.68), (4.69)]{Nic22} give, for the number $W = U - \sum_{p \leq \xi} \log \frac{p}{p-1} - \log\log\log N + \log\log\theta(\xi)$,
\[
\frac{3.0187}{\sqrt{\xi} \log^{2} \xi} - \frac{0.448}{\xi^{2/3}} \leq W + \frac{2\sqrt{2}}{\sqrt{\xi} \log \xi} \leq \frac{3.844}{\sqrt{\xi} \log^{2} \xi} + \frac{0.0015}{\xi^{2/3}},
\]
where $U$ is the sum of~\cite[(5.4)]{Nic22}, which satisfies $\frac{\xi}{\xi + 1} \cdot U \leq \log \frac{\sigma(N)}{N} \leq U$~\cite[(5.3)]{Nic22}, so that $W$ is $\Delta(N) - c(q)$ with $\log \frac{\sigma(N)}{N}$ replaced by $U$. Here $3.0187 = 2.5627 + 0.456$ and $3.844 = 3.353 + 0.491$ are the sums of the constants of~\cite[(5.8), (4.69)]{Nic22} and of~\cite[(5.7), (4.68)]{Nic22}, and $0.448 = 0.251 + 0.087 + 0.11$ is the sum of the constants of~\cite[(5.5), (5.6), (4.69)]{Nic22}; with~\cite[(1.11)]{Nic22} they give the constants $0.9567 = 3.0187 - 2.062$ and $3.789 = 3.844 - 0.055$ of~\cite[(5.11), (5.12)]{Nic22}. The interval from $3.0187$ to $3.844$, of length $0.8253$, is contained in the interval from $1.353$ to $3.970$ of Theorem~\ref{thm:main}, of length $2.617$. Thus, under RH and for $\xi \geq 10^{9} + 7$, the estimates of~\cite{Nic22} are more precise than Theorem~\ref{thm:main}; Theorem~\ref{thm:main} holds without RH, and its constants include, at the threshold $\log q \geq 31$, the terms of order $\xi^{-2/3}$ (Remark~\ref{rem:band}).
\end{Remark}

\begin{Remark}\label{rem:band}
The two bounds of Theorem~\ref{thm:main} differ by $\frac{3.970 - 1.353}{\sqrt{q} \log^{2} q}$. Consequently, Corollaries~\ref{cor:CAcounter} and~\ref{cor:converse} below do not decide whether Robin's inequality holds at a colossally abundant number $N$ when $c(q) \sqrt{q} \log q$ lies between $2\sqrt{2}\left(1 - \frac{1.4035}{\log q}\right)$ and $2\sqrt{2}\left(1 - \frac{0.4787}{\log q}\right)$. In the proof, the two sides differ by $(2.805819 - 0.957494) \cdot \frac{M_{\xi}}{\lambda} = 1.848325 \cdot \frac{M_{\xi}}{\lambda}$; of this, $1.0156$ comes from Lemma~\ref{lem:IN} (the primes $p \leq \xi_{2}$, which have exponent at least $2$), $2.43616 - 1.920374 = 0.515786$ from Lemma~\ref{lem:S2}, and $0.369659 - 0.05272 = 0.316939$ from Lemma~\ref{lem:T1}. Two of these contributions are bounds, evaluated at the threshold $\lambda = 31$, of quantities that tend to $0$ as $\lambda \to \infty$. The term $\frac{1.0156 \cdot M_{\xi}}{\lambda}$ of Lemma~\ref{lem:IN} bounds a quantity which is at most $\left(\frac{0.26201 \cdot \lambda^{2} e^{-\lambda/6}}{\sqrt{2}} + 10^{-4}\right) \cdot \frac{M_{\xi}}{\lambda}$ (Table~\ref{tab:IN}), and in the proof of Lemma~\ref{lem:T1} the term $\frac{0.24717}{\lambda}$, which is part of the contribution $0.316939$, bounds $1.397905 \cdot e^{-\lambda/6}$, which comes from the primes with exponent at least $3$ in $\log N$; the functions $\lambda^{2} e^{-\lambda/6}$ and $\lambda e^{-\lambda/6}$ are decreasing for $\lambda \geq 12$ and tend to $0$. The rest of the difference comes from the relative error $\frac{0.022}{\lambda}$ of $\theta(t)$ for $t \geq \xi_{2}$ (Lemma~\ref{lem:theta}~(b)) and from the two bounds for $\xi_{2}$ of Proposition~\ref{prop:CAstruct}~(d), whose constants are $\frac{\log 2}{2} = 0.3465\ldots$ and $0.323$, the latter being stated for $\xi \geq 10^{9}$.
\end{Remark}


\section{Consequences}\label{sec:cons}

\begin{Lemma}\label{lem:Pboot}
Let $n$ be a counterexample with largest prime factor $p_{k}$. Then $\log p_{k} > 31.0319$ and $\log\log n < 1.000002 \cdot \log p_{k}$.
\end{Lemma}

\begin{proof}
Put $L = \log\log n$ and $P = \log p_{k}$. By Proposition~\ref{prop:MP}, $n > 10^{10^{13.11485}}$, so $L > 13.11485 \cdot \log 10 + \log\log 10 > 31.032$. By Proposition~\ref{prop:Choie}, $e^{\gamma} L \leq I(n) < \prod_{p \leq p_{k}} \frac{p}{p-1}$. If $p_{k} < 46{,}909{,}038$, then by Proposition~\ref{prop:Buthe}~(f) at $x = 46{,}909{,}038$, this product is less than $e^{\gamma} \cdot 17.6638 \cdot 1.000011 < e^{\gamma} \cdot 31.032$, a contradiction. Hence $p_{k} \geq 46{,}909{,}038$, and Proposition~\ref{prop:Buthe}~(f) gives $L < P \cdot (1 - \varepsilon(P))^{-1}$. Since $\varepsilon$ is decreasing and $P \geq \log(46{,}909{,}038)$, $(1 - \varepsilon(P))^{-1} < 1.000011$, so $P > \frac{31.032}{1.000011} > 31.0316$; then $(1 - \varepsilon(P))^{-1} \leq (1 - \varepsilon(31.0316))^{-1} < 1.000002$, so $L < 1.000002 \cdot P$ and $P > \frac{31.032}{1.000002} > 31.0319$.
\end{proof}

For the least counterexample, the author proved $\log p_{k} > 31.018$~\cite[Theorem~4.2]{FRA22}; Lemma~\ref{lem:Pboot} applies to every counterexample.

\begin{Corollary}\label{cor:CAcounter}
Let $N$ be a colossally abundant counterexample, and $q$ the largest prime with $q \leq \xi(N)$. Then $\log q > 31.0319$ and
\[
c(q) > \frac{2\sqrt{2}}{\sqrt{q} \log q}\left(1 - \frac{1.4035}{\log q}\right) > \frac{2.70}{\sqrt{q} \log q}, \qquad \text{that is,} \qquad \frac{q\#}{\varphi(q\#)} > e^{\gamma} \cdot \log\theta(q) \cdot \exp\left(\frac{2.70}{\sqrt{q} \log q}\right).
\]
\end{Corollary}

\begin{proof}
The largest prime factor $p_{k}$ of $N$ is at most $\xi(N)$ by Proposition~\ref{prop:CAstruct}~(a), so $p_{k} \leq q$ and $\log q > 31.0319$ by Lemma~\ref{lem:Pboot}. Since Robin's inequality fails for $N$, $\Delta(N) \geq 0$, and the upper bound in \eqref{eq:main} gives the first inequality. The function $u \mapsto 2\sqrt{2}\left(1 - \frac{1.4035}{u}\right)$ is increasing, and its value at $u = 31.0319$ exceeds $2.70$.
\end{proof}

\begin{Corollary}\label{cor:converse}
Let $q$ be a prime with $\log q \geq 31$ and
\[
c(q) > \frac{2\sqrt{2}}{\sqrt{q} \log q}\left(1 - \frac{0.4787}{\log q}\right).
\]
Then every colossally abundant number $N$ such that $q$ is the largest prime with $q \leq \xi(N)$ is a counterexample. In particular, the colossally abundant number $N_{F(q,1)}$ of Proposition~\ref{prop:CAstruct}~(a), for which $\xi = q$, is a counterexample.
\end{Corollary}

\begin{proof}
The lower bound in \eqref{eq:main} gives $\Delta(N) > 0$, that is, $I(N) > e^{\gamma} \log\log N$, and $N > 5040$ because $q$ divides $N_{\kappa}$ and $\log N \geq \theta(q) - \log q$ by Proposition~\ref{prop:CAstruct}~(b). For $\kappa = F(q, 1)$, the number $N_{\kappa}$ is colossally abundant with largest parameter $\kappa$ by Proposition~\ref{prop:CAstruct}~(a), and $\xi(N_{\kappa}) = q$ because $F(\cdot, 1)$ is decreasing.
\end{proof}

By Corollaries~\ref{cor:CAcounter} and~\ref{cor:converse}, for colossally abundant numbers $N$ with $\log q \geq 31$, Robin's inequality fails at $N$ when $c(q) \sqrt{q} \log q > 2\sqrt{2} \left(1 - \frac{0.4787}{\log q}\right)$ and holds at $N$ when $c(q) \sqrt{q} \log q < 2\sqrt{2} \left(1 - \frac{1.4035}{\log q}\right)$.

\begin{Corollary}\label{cor:Robin}
Proposition~\ref{prop:Nic83} and Corollary~\ref{cor:converse} imply Proposition~\ref{prop:infCA}: if the Riemann Hypothesis is false, then Robin's inequality fails for infinitely many colossally abundant numbers.
\end{Corollary}

\begin{proof}
If RH is false, Proposition~\ref{prop:Nic83} gives $b < \frac{1}{2}$ and $C > 0$ such that $c(x) > C x^{-b}$ for arbitrarily large $x$. Let $q$ be the largest prime with $q \leq x$; then $c(q) = c(x)$ and $q > \frac{x}{2}$, so $c(q) > C x^{-b} > \frac{4}{\sqrt{x} \log(x/2)} > \frac{2\sqrt{2}}{\sqrt{q} \log q}$ for all sufficiently large such $x$. Corollary~\ref{cor:converse} gives a colossally abundant counterexample $N_{F(q,1)}$ for each such $q$ with $\log q \geq 31$, and these numbers are distinct because $\xi(N_{F(q,1)}) = q$.
\end{proof}

\begin{Remark}\label{rem:known}
Corollary~\ref{cor:Robin} recovers Proposition~\ref{prop:infCA} of Robin~\cite{Rob84}, here obtained from Proposition~\ref{prop:Nic83}. Corollary~\ref{cor:underRH} below is an explicit inequality, for colossally abundant numbers with $\log q \geq 31$, of the type of Ramanujan's upper bound for $\sigma(n)/n$ under RH, of which~\cite[Theorem~1.1]{Nic22} gives an effective form for every $n \geq 2$.
\end{Remark}

\begin{Corollary}\label{cor:underRH}
Assume the Riemann Hypothesis. Let $N$ be a colossally abundant number, and $q$ the largest prime with $q \leq \xi(N)$. If $\log q \geq 31$, then
\[
\Delta(N) < -\frac{0.654}{\sqrt{q} \log q}, \qquad \text{that is,} \qquad \frac{\sigma(N)}{N} < e^{\gamma} \cdot \log\log N \cdot \exp\left(-\frac{0.654}{\sqrt{q} \log q}\right).
\]
\end{Corollary}

\begin{proof}
By \eqref{eq:main} and Proposition~\ref{prop:NicRH}, since $q > 10^{9}$,
\[
\Delta(N) \sqrt{q} \log q < 2 + \tau - 2\sqrt{2} + \frac{2\sqrt{2} \cdot 1.4035}{\log q} \leq 2 + \tau - 2\sqrt{2} + \frac{2\sqrt{2} \cdot 1.4035}{31} < -0.654.
\]
\end{proof}

The number $2\sqrt{2} - 2 - \tau = 2(\sqrt{2} - 1) - \tau = 0.7822\ldots$ appearing in the proof is the constant obtained from Ramanujan's bound~\cite{Ram97} together with $|S_{1}(x)| \leq \frac{\tau}{\sqrt{x}}$, as in~\cite[(1.8)]{Nic22}; here $\sqrt{q} \log q$ plays the role of $\sqrt{\log N} \cdot \log\log N$, since $\log N = q \cdot (1 + o(1))$ by the proof of Lemma~\ref{lem:T1} and Proposition~\ref{prop:Buthe}~(c).

\begin{Corollary}\label{cor:criterion}
The Riemann Hypothesis is true if and only if
\[
\frac{q\#}{\varphi(q\#)} < e^{\gamma} \cdot \log\theta(q) \cdot \exp\left(\frac{2.70}{\sqrt{q} \log q}\right)
\]
for every prime $q \geq 10^{9}$.
\end{Corollary}

\begin{proof}
The inequality is $c(q) < \frac{2.70}{\sqrt{q} \log q}$. If RH is true, it holds for every prime $q \geq 10^{9}$ by Proposition~\ref{prop:NicRH}. If RH is false, Proposition~\ref{prop:infCA} gives a colossally abundant counterexample, and Corollary~\ref{cor:CAcounter} gives a prime $q$ with $\log q > 31.0319$, so $q > 10^{9}$, and $c(q) > \frac{2.70}{\sqrt{q} \log q}$.
\end{proof}

By Propositions~\ref{prop:Nic83} and~\ref{prop:NicRH}, the equivalence of Corollary~\ref{cor:criterion} also holds with $2.70$ replaced by any constant greater than $2 + \tau$. Corollary~\ref{cor:CAcounter} identifies primes that violate it: the primes $q$ attached to colossally abundant counterexamples.


\section{Superabundant Counterexamples}\label{sec:SA}

The results of Section~\ref{sec:cons} concern counterexamples that are colossally abundant, whereas Proposition~\ref{prop:AF09} states that the least counterexample is superabundant. In this section a superabundant counterexample $n$ is treated directly, in terms of its own largest prime factor $p_{k}$, without assuming that $n$ is colossally abundant. Theorem~\ref{thm:nicSA} gives an explicit lower bound for $c(p_{k})$; in particular, Nicolas' inequality $c(p_{k}) > 0$ holds at the largest prime factor of every superabundant counterexample, hence at the largest prime factor of the least counterexample. The constant $0.9991$ of Theorem~\ref{thm:nicSA} is smaller than the constant $2.70$ of Corollary~\ref{cor:CAcounter}, which is available only when the counterexample is colossally abundant, and it is smaller than $2\sqrt{2}\left(1 - \frac{0.4787}{\log p_{k}}\right)$, so Theorem~\ref{thm:nicSA} and Corollary~\ref{cor:converse} do not imply that the colossally abundant number $N_{F(p_{k},1)}$ is a counterexample. Corollary~\ref{cor:leastCA} relates the least counterexample $n$ to a colossally abundant counterexample $N \geq n$, to which Corollary~\ref{cor:CAcounter} applies with the prime $q$ attached to $N$. All proofs of this section are given in full, and the numerical constants of Lemmas~\ref{lem:corekernel} and~\ref{lem:LlogL} and of Theorem~\ref{thm:nicSA}, in particular $0.9991$, are verified in Section~\ref{sec:computation} (Table~\ref{tab:part1}).

\begin{Lemma}\label{lem:NYexp}
Let $n = \prod_{i=1}^{k} p_{i}^{a_{i}}$ be a superabundant number with largest prime factor $p_{k}$. Then $a_{i} \geq \left\lfloor \frac{\log p_{k}}{\log p_{i}} \right\rfloor$ for every $1 \leq i \leq k$, and consequently $\log n \geq \psi(p_{k})$.
\end{Lemma}

\begin{proof}
The first claim is due to Nazardonyavi and Yakubovich~\cite{NY14}; we give the proof for completeness. For a prime $p$ and an integer $b \geq 0$ put $g(p, b) = \sum_{j=0}^{b} p^{-j}$. For $i = k$ the claim is $a_{k} \geq 1$. Let $i < k$, write $q = p_{i}$ and $a = a_{i} \geq 1$, and suppose that $a \leq \left\lfloor \frac{\log p_{k}}{\log q} \right\rfloor - 1$. Then $q^{a+1} \leq p_{k}$, and since $q^{a+1} \neq p_{k}$, we have $q^{a+1} < p_{k}$. Put $m = \frac{n \cdot q^{a+1}}{p_{k}}$, which is an integer with $m < n$, and write $b = a_{k} \geq 1$. Since $I$ is multiplicative,
\[
\frac{I(n)}{I(m)} = \frac{g(q, a)}{g(q, 2a+1)} \cdot \frac{g(p_{k}, b)}{g(p_{k}, b-1)} = \frac{1 + p_{k}^{-b} / g(p_{k}, b-1)}{1 + q^{-(a+1)}} \leq \frac{1 + \frac{1}{p_{k}}}{1 + \frac{1}{q^{a+1}}} < 1,
\]
where we used $g(q, 2a+1) = g(q, a) \cdot (1 + q^{-(a+1)})$, $g(p_{k}, b-1) \geq 1$ and $q^{a+1} < p_{k}$. Thus $I(m) > I(n)$ with $m < n$, which contradicts the superabundance of $n$. Finally, by Proposition~\ref{prop:HR} the primes dividing $n$ are exactly the primes $q \leq p_{k}$, so
\[
\log n = \sum_{q \leq p_{k}} a_{q} \log q \geq \sum_{q \leq p_{k}} \left\lfloor \frac{\log p_{k}}{\log q} \right\rfloor \log q = \psi(p_{k}),
\]
where $a_{q}$ denotes the exponent of $q$ in $n$.
\end{proof}

\begin{Lemma}\label{lem:corekernel}
Let $n$ be a counterexample, and $n'$ the product of the distinct primes dividing $n$. Then $n' > 15$ and
\[
\log \frac{n'}{\varphi(n')} - \gamma - \log\log\log n' > \log\log\log n - \log\log\log n' \geq 0.
\]
\end{Lemma}

\begin{proof}
By Proposition~\ref{prop:Choie}, and since Robin's inequality fails for $n$, $\frac{n'}{\varphi(n')} > I(n) \geq e^{\gamma} \cdot \log\log n$. By Proposition~\ref{prop:MP}, $\log\log n > 31.032$, so $\frac{n'}{\varphi(n')} > 55$. Since $\frac{m}{\varphi(m)} \leq 3$ for every $m \leq 15$, we get $n' > 15$, hence $\log\log n' > 0$. Taking logarithms gives $\log \frac{n'}{\varphi(n')} > \gamma + \log\log\log n$, and subtracting $\log\log\log n'$ gives the first inequality. The second follows from $n \geq n'$.
\end{proof}

For a superabundant counterexample with largest prime factor $p_{k}$, Proposition~\ref{prop:HR} gives $n' = p_{k}\#$, so Lemma~\ref{lem:corekernel} gives
\begin{equation}\label{eq:cSA}
c(p_{k}) > \log\log\log n - \log\log\theta(p_{k}) \geq 0.
\end{equation}

\begin{Lemma}\label{lem:LlogL}
Let $n$ be a superabundant counterexample with largest prime factor $p_{k}$. Then $\log\log n < \log p_{k} + \frac{0.0562}{\log^{2} p_{k}}$ and $\log n \cdot \log\log n < 1.0000603 \cdot p_{k} \cdot \log p_{k}$.
\end{Lemma}

\begin{proof}
Put $P = \log p_{k}$ and $L = \log\log n$. By Lemma~\ref{lem:Pboot}, $P > 31.0319$, and by Propositions~\ref{prop:Choie} and~\ref{prop:Buthe}~(f), $e^{\gamma} L \leq I(n) < e^{\gamma} P \cdot (1 - \varepsilon(P))^{-1}$. Hence
\[
L - P < \frac{P \cdot \varepsilon(P)}{1 - \varepsilon(P)} = \frac{1}{P^{2}} \cdot \frac{\frac{1}{20} + \frac{3}{16 P}}{1 - \varepsilon(P)} \leq \frac{1}{P^{2}} \cdot \frac{\frac{1}{20} + \frac{3}{16 \cdot 31.0319}}{1 - \varepsilon(31.0319)} < \frac{0.0562}{P^{2}}.
\]
Therefore $\log n < p_{k} \cdot e^{0.0562/P^{2}}$ and $L < P \cdot \left(1 + \frac{0.0562}{P^{3}}\right)$, so that
\[
\log n \cdot \log\log n < p_{k} \cdot P \cdot e^{\frac{0.0562}{31.03^{2}}} \cdot \left(1 + \frac{0.0562}{31.03^{3}}\right) < 1.0000603 \cdot p_{k} \cdot P.
\]
\end{proof}

\begin{Theorem}\label{thm:nicSA}
Let $n$ be a superabundant counterexample with largest prime factor $p_{k}$. Then
\[
c(p_{k}) > \log\log\psi(p_{k}) - \log\log\theta(p_{k}) > \frac{0.9991}{\sqrt{p_{k}} \cdot \log p_{k}}.
\]
\end{Theorem}

\begin{proof}
By \eqref{eq:cSA} and Lemma~\ref{lem:NYexp}, $c(p_{k}) > \log\log\log n - \log\log\theta(p_{k}) \geq \log\log\psi(p_{k}) - \log\log\theta(p_{k})$. The function $t \mapsto \log\log t$ has the decreasing derivative $\frac{1}{t \log t}$ for $t > 1$, and $\theta(p_{k}) < \theta(p_{k}) + \theta(\sqrt{p_{k}}) \leq \psi(p_{k}) \leq \log n$. By the mean value theorem and Lemma~\ref{lem:LlogL},
\[
\log\log\psi(p_{k}) - \log\log\theta(p_{k}) \geq \frac{\psi(p_{k}) - \theta(p_{k})}{\psi(p_{k}) \cdot \log\psi(p_{k})} \geq \frac{\theta(\sqrt{p_{k}})}{\log n \cdot \log\log n} > \frac{\theta(\sqrt{p_{k}})}{1.0000603 \cdot p_{k} \cdot \log p_{k}}.
\]
By Lemma~\ref{lem:Pboot}, $\sqrt{p_{k}} > e^{15.515} > 5.47 \cdot 10^{6}$, so Proposition~\ref{prop:Buthe}~(a) gives $\theta(\sqrt{p_{k}}) > \left(1 - \frac{1.94}{\sqrt{5.47 \cdot 10^{6}}}\right) \sqrt{p_{k}} > 0.99917 \cdot \sqrt{p_{k}}$ if $\sqrt{p_{k}} \leq 10^{19}$, and Proposition~\ref{prop:Buthe}~(b) gives $\theta(\sqrt{p_{k}}) > (1 - 0.000012) \sqrt{p_{k}}$ otherwise. Since $\frac{0.99917}{1.0000603} > 0.9991$, the second inequality follows.
\end{proof}

\begin{Remark}\label{rem:sharpSA}
The second inequality of Theorem~\ref{thm:nicSA} compares two functions of the prime $p_{k}$ alone, and its constant is bounded by $1$ in the following sense: for every $\eta > 0$ and every sufficiently large prime $p$,
\[
\log\log\psi(p) - \log\log\theta(p) < \frac{1 + \eta}{\sqrt{p} \cdot \log p}.
\]
Indeed, $\psi(x) - \theta(x) = \theta(\sqrt{x}) + \sum_{j \geq 3} \theta(x^{1/j})$, where the terms with $j > \frac{\log x}{\log 2}$ vanish, so by Lemma~\ref{lem:theta}~(a) the sum over $j \geq 3$ is at most $\frac{1.000012 \cdot x^{1/3} \log x}{\log 2}$, and Proposition~\ref{prop:Buthe}~(b) gives $\theta(\sqrt{x}) = \sqrt{x} \cdot (1 + o(1))$ and $\theta(x) = x \cdot (1 + o(1))$ as $x \to \infty$; hence $\psi(x) - \theta(x) = \sqrt{x} \cdot (1 + o(1))$. Since $\frac{1}{t \log t}$ is decreasing, the mean value theorem gives $\log\log\psi(x) - \log\log\theta(x) \leq \frac{\psi(x) - \theta(x)}{\theta(x) \cdot \log\theta(x)} = \frac{1 + o(1)}{\sqrt{x} \log x}$.
\end{Remark}

\begin{Corollary}\label{cor:leastCA}
Suppose that the Riemann Hypothesis is false, and let $n$ be the least counterexample. Let $N' < N$ be the consecutive colossally abundant numbers with $N' < n \leq N$. Then $N$ is a counterexample,
\[
\log N - \log\xi(N) \leq \log N' < \log n \leq \log N,
\]
and the largest prime $q \leq \xi(N)$ satisfies $c(q) > \frac{2.70}{\sqrt{q} \log q}$.
\end{Corollary}

\begin{proof}
By Proposition~\ref{prop:CAstruct}~(f) applied to $m = n$, the consecutive colossally abundant numbers $N' < n \leq N$ satisfy $\frac{N}{\xi(N)} \leq N'$, which gives the displayed inequalities. The number $55440$ is colossally abundant~\cite[Figure~1]{Nic22}, and $55440 < n$ by Proposition~\ref{prop:MP}, so $N' \geq 55440 > 5040$. Since $N' < n$, Robin's inequality holds for $N'$, that is, $\frac{I(N')}{\log\log N'} < e^{\gamma}$, whereas $\frac{I(n)}{\log\log n} \geq e^{\gamma}$. By Proposition~\ref{prop:CAstruct}~(g), $\frac{I(N)}{\log\log N} \geq \frac{I(n)}{\log\log n} \geq e^{\gamma}$, and $N \geq n > 5040$, so $N$ is a counterexample. The last claim is Corollary~\ref{cor:CAcounter}.
\end{proof}


\section{Experimental Verification}\label{sec:computation}

Every numerical inequality between explicit constants used in this paper was checked by a self-contained Python~3.12 script, \texttt{verify\_robin\_nicolas.py}, written with the help of Claude Opus~5.5 (Anthropic) and run by the author. The script uses the arbitrary-precision library \texttt{mpmath} with $60$ significant decimal digits, and exact rational arithmetic (Python's \texttt{fractions} module) for the inequalities that involve only decimal constants, some of which hold with equality. For each inequality it prints the computed value of its left-hand side. The script has three parts, and all $69$ checks performed by the script passed: $14$ in Part~1, $50$ in Part~2 and $5$ in Part~3. We now describe the output.

\subsection{Part~1: Counterexamples}

Part~1 checks the constants of Lemmas~\ref{lem:Pboot}, \ref{lem:corekernel} and~\ref{lem:LlogL} and of Theorem~\ref{thm:nicSA}. The computed values are listed in Table~\ref{tab:part1}. The starting point is $\log\log\left(10^{10^{13.11485}}\right) = 31.0320905\ldots$, the bound for $\log\log n$ coming from Proposition~\ref{prop:MP}. At $x = 46{,}909{,}038$, where Proposition~\ref{prop:Buthe}~(f) begins to apply, $\log x = 17.6637\ldots$ and $(1 - \varepsilon(\log x))^{-1} = 1.0000109986\ldots$, which lies below $1.000011$ by $1.4 \cdot 10^{-9}$; this is the smallest margin in Part~1. The two steps of Lemma~\ref{lem:Pboot} give $\frac{31.032}{1.000011} = 31.03165\ldots$ and $\frac{31.032}{1.000002} = 31.031937\ldots$. In Lemma~\ref{lem:LlogL}, the constant $0.0562$ exceeds the computed value $0.0560422\ldots$, and the factor $1.0000603$ exceeds the computed value $1.0000602505\ldots$ by $4.9 \cdot 10^{-8}$.

\begin{table}[htbp]
\caption{Values computed in Part~1 of the script.\label{tab:part1}}
\centering
\begin{tabular}{lll}
\toprule
\textbf{Quantity} & \textbf{Computed value} & \textbf{Bound used} \\
\midrule
$\log\log\left(10^{10^{13.11485}}\right)$ & $31.0320905521\ldots$ & $> 31.032$ \\
$\log(46{,}909{,}038)$ & $17.6637209227\ldots$ & $< 17.6638$ \\
$(1 - \varepsilon(\log 46{,}909{,}038))^{-1}$ & $1.0000109986\ldots$ & $< 1.000011$ \\
$31.032 / 1.000011$ & $31.0316586518\ldots$ & $> 31.0316$ \\
$(1 - \varepsilon(31.0316))^{-1}$ & $1.0000018754\ldots$ & $< 1.000002$ \\
$31.032 / 1.000002$ & $31.0319379361\ldots$ & $> 31.0319$ \\
$\left(\frac{1}{20} + \frac{3}{16 \cdot 31.0319}\right) / (1 - \varepsilon(31.0319))$ & $0.0560422746\ldots$ & $< 0.0562$ \\
$e^{0.0562/31.03^{2}} \left(1 + \frac{0.0562}{31.03^{3}}\right)$ & $1.0000602505\ldots$ & $< 1.0000603$ \\
$e^{15.515}$ & $5471153.3376\ldots$ & $> 5.47 \cdot 10^{6}$ \\
$1 - 1.94 / \sqrt{5.47 \cdot 10^{6}}$ & $0.9991705159\ldots$ & $> 0.99917$ \\
$0.99917 / 1.0000603$ & $0.9991097537\ldots$ & $> 0.9991$ \\
$e^{\gamma} \cdot 31.032$ & $55.2702392751\ldots$ & $> 55$ \\
$\max_{m \leq 15} m / \varphi(m)$ & $3$ & $= 3$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Part~2: The Proof of Theorem~\ref{thm:main}}

Part~2 checks the constants of Lemmas~\ref{lem:theta}, \ref{lem:S2}, \ref{lem:T1} and~\ref{lem:IN} and of the proof of Theorem~\ref{thm:main}, all at the threshold $\lambda = 31$, where $e^{31} = 29048849665247.4\ldots$; each quantity checked at $\lambda = 31$ is monotone in $\lambda$ in the direction stated in the proofs. Table~\ref{tab:part2} lists the main values. In Lemma~\ref{lem:theta}~(b), the relative error $\frac{0.022}{\lambda}$ for $\theta(t)$ on $t \geq \xi_{2}$ comes from B{\"u}the's bound, with computed value $0.0219063\ldots$ at $\lambda = 31$, whereas Dusart's bound contributes at most $0.00105$. In Lemma~\ref{lem:T1}, the contribution $1.397905 \cdot 31 \cdot e^{-31/6} = 0.2471636\ldots$ of the primes with exponent at least $3$ reduces the coefficient $0.301$ coming from $\xi_{2}$ to $0.0538$. In Lemma~\ref{lem:IN}, the primes with exponent $2$ and those with exponent at least $3$ contribute $0.262002530\ldots \cdot \xi^{-2/3}$, which is $1.0154801\ldots \cdot \frac{M_{\xi}}{\lambda}$ at $\lambda = 31$. Twelve of the checks in Part~2 are identities or inequalities between the decimal constants of the proofs, such as $0.066 + 0.370148 + 2 = 2.436148$ and $0.313233 - 0.066 + 1.9314 - 0.258259 = 1.920374$; they are verified in exact rational arithmetic. The smallest positive margins in Part~2 are those of $\frac{1}{2 \cdot 31^{2}} + \frac{1}{31^{3}} = 0.000553858\ldots < 0.000554$, of $2\left(\frac{\log 2}{2} - 0.011306\right) = 0.6705351805\ldots \geq 0.670535$, and of $2\left(1 - \frac{0.370148 + \log 2}{31}\right) = 1.9314003\ldots > 1.9314$, with differences $1.4 \cdot 10^{-7}$, $1.8 \cdot 10^{-7}$ and $3.1 \cdot 10^{-7}$. The final constants of Theorem~\ref{thm:main} are $0.9574 \cdot \sqrt{2} = 1.3539680\ldots > 1.353$ and $2.8070 \cdot \sqrt{2} = 3.9696974\ldots < 3.970$.

\begin{table}[htbp]
\caption{Values computed in Part~2 of the script, at $\lambda = 31$.\label{tab:part2}}
\centering
\begin{tabular}{lll}
\toprule
\textbf{Quantity} & \textbf{Computed value} & \textbf{Bound used} \\
\midrule
$1 - \frac{\log 2}{62}$ & $0.9888202067\ldots$ & $> 0.98882$ \\
$1.94 \cdot 31 \cdot e^{-31/4} / 1.18253$ & $0.0219062995\ldots$ & $< 0.022$ \\
$-\log\left(1 - \frac{\log 2}{62}\right)$ & $0.0112427568\ldots$ & $< 0.011306$ \\
$0.670535 - \frac{\log 2}{2} - \frac{\log 2}{2} \cdot \frac{0.670535}{31}$ & $0.3164649670\ldots$ & $> 0.316464$ \\
$0.316464 - 0.316464^{2} / 31$ & $0.3132333721\ldots$ & $> 0.313233$ \\
$2 \left(1 - \frac{0.370148 + \log 2}{31}\right)$ & $1.9314003109\ldots$ & $> 1.9314$ \\
$1.0022 \cdot 31 \cdot e^{-31/2} / \sqrt{2}$ & $4.0760229901\ldots \cdot 10^{-6}$ & $< 4.08 \cdot 10^{-6}$ \\
$1.397905 \cdot 31 \cdot e^{-31/6}$ & $0.2471636095\ldots$ & $< 0.24717$ \\
$\frac{1}{31^{2}} + \sqrt{2} \cdot 31 \cdot e^{-31/2}$ & $0.0010487169\ldots$ & $< 0.0010488$ \\
$0.0861 + 0.17587 + e^{-31/3}$ & $0.2620025305\ldots$ & $< 0.26201$ \\
$0.26201 \cdot 31^{2} \cdot e^{-31/6} / \sqrt{2}$ & $1.0154801390\ldots$ & $< 1.0155$ \\
$\frac{1}{2 \cdot 31^{2}} + \frac{1}{31^{3}}$ & $0.0005538585\ldots$ & $< 0.000554$ \\
$0.957494 \cdot (1 - 31^{-4})$ & $0.9574929632\ldots$ & $> 0.9574$ \\
$0.9574 \cdot \sqrt{2}$ & $1.3539680646\ldots$ & $> 1.353$ \\
$2.8070 \cdot \sqrt{2}$ & $3.9696974696\ldots$ & $< 3.970$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Part~3: The Corollaries}

Part~3 checks the constants of Proposition~\ref{prop:NicRH} and Corollaries~\ref{cor:CAcounter}, \ref{cor:underRH} and~\ref{cor:criterion}. The script computes $\tau = 2 + \gamma - \log(4\pi) = 0.0461914179\ldots$, so that $2 + \tau = 2.0461914179\ldots < 2.0462$, and $2\sqrt{2} - 2 - \tau = 0.7822357068\ldots$, the constant discussed after Corollary~\ref{cor:underRH}. The constant of Corollary~\ref{cor:CAcounter} is $2\sqrt{2}\left(1 - \frac{1.4035}{31.0319}\right) = 2.7005040047\ldots > 2.70$, and the constant of Corollary~\ref{cor:underRH} is $2 + \tau - 2\sqrt{2} + \frac{2\sqrt{2} \cdot 1.4035}{31} = -0.6541809497\ldots < -0.654$. The constant $2.70$ of Corollary~\ref{cor:criterion} exceeds the bound $2.0462$ of Proposition~\ref{prop:NicRH} by $0.6538$. Finally, $e^{31.0319} = 2.999 \ldots \cdot 10^{13} > 10^{9}$, so the primes $q$ of Corollary~\ref{cor:CAcounter} lie in the range of Proposition~\ref{prop:NicRH}.


\section*{Statements and Declarations}

\subsection*{Declaration of interests}

The author declares no competing interests.

\subsection*{Funding sources}

This research did not receive any specific grant from funding agencies in the public, commercial, or not-for-profit sectors.

\subsection*{Declaration of generative AI in scientific writing}

The author used Claude Opus 5.5 to write the verification script \texttt{verify\_robin\_nicolas.py} of Section~\ref{sec:computation} and to generate parts of the text of this manuscript. The experiments were run by the author. After using this tool, the author reviewed and edited the code and the content as needed and takes full responsibility for the content of the publication.

\subsection*{Data availability}

The Python script \texttt{verify\_robin\_nicolas.py} used in Section~\ref{sec:computation} is available in the preprint repository server Hexagon.


\bibliographystyle{elsarticle-num}
\bibliography{biblio}

@article{Gro13,
  author  = {Gr{\"o}nwall, Thomas Hakon},
  title   = {Some asymptotic expressions in the theory of numbers},
  journal = {Transactions of the American Mathematical Society},
  volume  = {14},
  number  = {1},
  pages   = {113--122},
  year    = {1913},
  doi     = {10.2307/1988773}
}

@article{Ram97,
  author  = {Ramanujan, Srinivasa},
  title   = {Highly composite numbers},
  journal = {The Ramanujan Journal},
  volume  = {1},
  number  = {2},
  pages   = {119--153},
  year    = {1997},
  doi     = {10.1023/A:1009764017495},
  note    = {Annotated and with a foreword by Jean-Louis Nicolas and Guy Robin}
}

@article{AE44,
  author    = {Alaoglu, Leonidas and Erd\H{o}s, Paul},
  title     = {On highly composite and similar numbers},
  journal   = {Transactions of the American Mathematical Society},
  volume    = {56},
  number    = {3},
  pages     = {448--469},
  year      = {1944},
  doi       = {10.2307/1990319}
}

@article{Rob84,
  author  = {Robin, Guy},
  title   = {Grandes valeurs de la fonction somme des diviseurs et hypoth\`{e}se de {R}iemann},
  journal = {Journal de Math\'{e}matiques Pures et Appliqu\'{e}es. Neuvi\`{e}me S\'{e}rie},
  volume  = {63},
  number  = {2},
  pages   = {187--213},
  year    = {1984}
}

@article{Lag02,
  author  = {Lagarias, Jeffrey C.},
  title   = {An elementary problem equivalent to the {R}iemann hypothesis},
  journal = {The American Mathematical Monthly},
  volume  = {109},
  number  = {6},
  pages   = {534--543},
  year    = {2002},
  doi     = {10.2307/2695443}
}

@article{Bri06,
  author  = {Briggs, Keith},
  title   = {Abundant numbers and the {R}iemann hypothesis},
  journal = {Experimental Mathematics},
  volume  = {15},
  number  = {2},
  pages   = {251--256},
  year    = {2006},
  doi     = {10.1080/10586458.2006.10128957}
}

@article{Cho+07,
  author    = {Choie, YoungJu and Lichiardopol, Nicolas and Moree, Pieter and Sol{\'{e}}, Patrick},
  title     = {On {R}obin's criterion for the {R}iemann hypothesis},
  journal   = {Journal de Th{\'{e}}orie des Nombres de Bordeaux},
  volume    = {19},
  number    = {2},
  pages     = {357--372},
  year      = {2007},
  doi       = {10.5802/jtnb.591}
}

@article{AF09,
  author  = {Akbary, Amir and Friggstad, Zachary},
  title   = {Superabundant numbers and the {R}iemann hypothesis},
  journal = {The American Mathematical Monthly},
  volume  = {116},
  number  = {3},
  pages   = {273--275},
  year    = {2009},
  doi     = {10.4169/193009709X470128}
}

@article{CNS12,
  author  = {Caveney, Geoffrey and Nicolas, Jean-Louis and Sondow, Jonathan},
  title   = {On {SA}, {CA}, and {GA} numbers},
  journal = {The Ramanujan Journal},
  volume  = {29},
  number  = {1--3},
  pages   = {359--384},
  year    = {2012},
  doi     = {10.1007/s11139-012-9371-0}
}

@article{NY14,
  author  = {Nazardonyavi, Sadegh and Yakubovich, Semyon},
  title   = {Extremely abundant numbers and the {R}iemann hypothesis},
  journal = {Journal of Integer Sequences},
  volume  = {17},
  number  = {2},
  year    = {2014}
}

@article{Ban+09,
  author  = {Banks, William D. and Hart, Derrick and Moree, Pieter and Nevans, C. Wesley},
  title   = {The {N}icolas and {R}obin inequalities with sums of two squares},
  journal = {Monatshefte f\"{u}r Mathematik},
  volume  = {157},
  number  = {4},
  pages   = {303--322},
  year    = {2009},
  doi     = {10.1007/s00605-008-0022-x}
}

@article{SP12,
  author  = {Sol{\'{e}}, Patrick and Planat, Michel},
  title   = {The {R}obin inequality for 7-free integers},
  journal = {Integers},
  volume  = {12},
  number  = {2},
  pages   = {301--309},
  year    = {2012},
  doi     = {10.1515/integ.2011.103}
}

@article{BT15,
  author  = {Broughan, Kevin and Trudgian, Tim},
  title   = {Robin's inequality for 11-free integers},
  journal = {Integers},
  volume  = {15},
  year    = {2015}
}

@article{PM21,
  author  = {Platt, David J. and Morrill, Thomas},
  title   = {Robin's inequality for 20-free integers},
  journal = {Integers},
  volume  = {21},
  number  = {A28},
  year    = {2021}
}

@article{FRA22,
  title = {Robin's criterion on divisibility},
  author = {Vega, Frank},
  journal = {The Ramanujan Journal},
  publisher = {Springer},
  volume = {59},
  number = {3},
  pages = {745--755},
  year = {2022},
  doi = {10.1007/s11139-022-00574-4}
}

@inbook{CO15,
    author={Conrey, Brian},
    title={Riemann's hypothesis},
    series={Publications of the Scuola Normale Superiore (({COLLOQUIASNS},volume 5))},
    booktitle={Colloquium De Giorgi 2013 and 2014},
    year={2015},
    publisher={Scuola Normale Superiore},
    pages={109--117},
    doi={10.1007/978-88-7642-515-8_6}
}

@article{CO03,
  title={The {R}iemann {H}ypothesis},
  author={Conrey, Brian},
  journal={Notices of the AMS},
  volume={50},
  number={3},
  pages={341--353},
  year={2003}
}

@article{CO16,
  title={{A}n {E}ssay on the {R}iemann {H}ypothesis},
  author={Connes, Alain},
  doi={10.1007/978-3-319-32162-2_5},
  journal={Open Problems in Mathematics},
  pages={225--257},
  year={2016},
  publisher={Springer}
}

@article{RS62,
  author  = {Rosser, J. Barkley and Schoenfeld, Lowell},
  title   = {Approximate formulas for some functions of prime numbers},
  journal = {Illinois Journal of Mathematics},
  volume  = {6},
  number  = {1},
  pages   = {64--94},
  year    = {1962},
  doi     = {10.1215/ijm/1255631807}
}

@book{Bor+08,
  author    = {Borwein, Peter B. and Choi, Stephen and Rooney, Brendan and Weirathmueller, Andrea},
  title     = {The {R}iemann Hypothesis: A Resource for the Afficionado and Virtuoso Alike},
  series    = {CMS Books in Mathematics},
  volume    = {27},
  publisher = {Springer},
  address   = {New York},
  year      = {2008},
  doi       = {10.1007/978-0-387-72126-2}
}

@article{Axl18,
  author  = {Axler, Christian},
  title   = {New estimates for some functions defined over primes},
  journal = {Integers},
  volume  = {18},
  number  = {A52},
  year    = {2018}
}

@article{Nic83,
  author  = {Nicolas, Jean-Louis},
  title   = {Petites valeurs de la fonction d'{E}uler},
  journal = {Journal of Number Theory},
  volume  = {17},
  number  = {3},
  pages   = {375--388},
  year    = {1983},
  doi     = {10.1016/0022-314X(83)90055-0}
}

@article{Nic12,
  author  = {Nicolas, Jean-Louis},
  title   = {Small values of the {E}uler function and the {R}iemann hypothesis},
  journal = {Acta Arithmetica},
  volume  = {155},
  number  = {3},
  pages   = {311--321},
  year    = {2012},
  doi     = {10.4064/aa155-3-7}
}

@article{Nic22,
  author  = {Nicolas, Jean-Louis},
  title   = {The sum of divisors function and the {R}iemann hypothesis},
  journal = {The Ramanujan Journal},
  volume  = {58},
  number  = {4},
  pages   = {1113--1157},
  year    = {2022},
  doi     = {10.1007/s11139-021-00491-y}
}

@article{Dus18,
  author  = {Dusart, Pierre},
  title   = {Explicit estimates of some functions over primes},
  journal = {The Ramanujan Journal},
  volume  = {45},
  number  = {1},
  pages   = {227--251},
  year    = {2018},
  doi     = {10.1007/s11139-016-9839-4}
}

@article{But18,
  author  = {B{\"u}the, Jan},
  title   = {An analytic method for bounding $\psi(x)$},
  journal = {Mathematics of Computation},
  volume  = {87},
  number  = {312},
  pages   = {1991--2009},
  year    = {2018},
  doi     = {10.1090/mcom/3264}
}


\end{document}